\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{mathtools,amsthm,amssymb}
\usepackage[margin=1.05in]{geometry}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[font=small,labelsep=period,labelfont=bf]{caption}
\definecolor{kept}{RGB}{19,69,98}
\definecolor{cut}{RGB}{155,53,27}
\definecolor{paperlink}{RGB}{0,0,114}
\tikzset{treefig/.style={vtx/.style={circle,fill=kept,inner sep=0pt,minimum size=5pt},
  port/.style={circle,draw=kept,fill=white,line width=.7pt,inner sep=0pt,minimum size=5.5pt},
  bond/.style={draw=kept,line width=.8pt},
  fld/.style={font=\small,inner sep=3.5pt},
  act/.style={font=\footnotesize,text=black!60,inner sep=2.5pt},
  ratio/.style={text=cut,inner sep=0pt},
  map/.style={font=\footnotesize,text=kept,inner sep=3pt},
  inp/.style={font=\small,inner sep=2.5pt,below},
  ghost/.style={draw=black!30,line width=.6pt,densely dashed},
  gport/.style={circle,draw=black!30,fill=white,line width=.7pt,inner sep=0pt,minimum size=5.5pt},
  head/.style={text=kept,anchor=base},
  dep/.style={font=\footnotesize,text=black!60}}}
\usepackage{aliascnt}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linktoc=all,
  linkcolor=paperlink,citecolor=paperlink,urlcolor=paperlink,
  pdfstartview=Fit,
  pdftitle={The Ising Model All in One: Lee--Yang Zeros, Strong Spatial Mixing, Spectral Independence, Counting, Optimal Mixing, and Perfect Sampling},
  pdfauthor={Ke Shi and Shuai Shao},
  pdfsubject={Ferromagnetic Ising model, stability, zero-freeness, strong spatial mixing, spectral independence, deterministic counting, optimal mixing, perfect sampling}}
\usepackage[capitalise,noabbrev]{cleveref}
\usepackage{enumitem}
\setlist[itemize]{leftmargin=2em,itemsep=0.25em,topsep=0.35em}
\setlist[enumerate]{leftmargin=2.25em,itemsep=0.25em,topsep=0.35em}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\crefname{theorem}{Theorem}{Theorems}
\newcommand{\NewTheoremWithAlias}[2]{%
  \newaliascnt{#1}{theorem}%
  \newtheorem{#1}[#1]{#2}%
  \aliascntresetthe{#1}%
  \crefname{#1}{#2}{#2s}%
  \Crefname{#1}{#2}{#2s}}
\NewTheoremWithAlias{lemma}{Lemma}
\NewTheoremWithAlias{corollary}{Corollary}
\NewTheoremWithAlias{proposition}{Proposition}

\newcommand{\D}{\mathbb{D}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\vlambda}{\boldsymbol{\lambda}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Rea}{\operatorname{Re}}
\DeclareMathOperator{\Ent}{Ent}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\TV}{TV}

\author{}
\date{}

\begin{document}
\begin{center}
{\LARGE\bfseries The Ising Model All in One:\par}
\medskip
{\large\bfseries Lee--Yang Zeros, Strong Spatial Mixing, Spectral Independence,\\ Counting, Optimal Mixing, and Perfect Sampling\par}
\bigskip
\begin{tabular}{@{}c@{\hspace{4em}}c@{}}
{\large Ke Shi} & {\large Shuai Shao}\\[2pt]
{\small\href{mailto:self.ke.shi@gmail.com}{\texttt{self.ke.shi@gmail.com}}} & {\small\href{mailto:shao10@ustc.edu.cn}{\texttt{shao10@ustc.edu.cn}}}
\end{tabular}\par
\medskip
{\small University of Science and Technology of China\par}
\end{center}
\medskip

\begin{abstract}
Following the edge-deletion approach of Shao and Shi~\cite{shao2025zero}, we derive five results for the ferromagnetic Ising model from a single recursion equipped with a stability property: inserting an edge updates ratios of partition functions by a map that preserves the right half-plane.
\begin{enumerate}[label=(\arabic*),leftmargin=*,align=left]
 \item \textbf{Lee--Yang zeros.} All zeros lie on the unit circle, and they are simple if the edges with~$\beta_e>1$ connect~$G$.
 \item \textbf{Strong spatial mixing.} Degree-free bounds for edge ratios and random-cluster marginals.
 \item \textbf{Spectral independence.} A degree-free bound on the total influence of one random-cluster edge on all others.
 \item \textbf{Deterministic counting.} A Weitz-type FPTAS at bounded degree. Its estimates are exactly the free truncations of one Ising tree of maximum degree three, so it is Weitz's algorithm in its original form.
 \item \textbf{Optimal mixing and perfect sampling.} By a new entropy argument, random-cluster dynamics mix in~$\Theta(m\log(m/\eps))$ steps uniformly for all degrees, and exact Ising spins take~$O(n+m\log m)$ expected time. As a consequence, the Swendsen--Wang dynamics mix in~$O(m\log(m\log(2\beta_{\max})/\eps))$ steps uniformly for all degrees, where~$\beta_{\max}=\max_e\beta_e$.
\end{enumerate}
\noindent In~(2)--(5) the fields satisfy~$|\lambda_v|\le\lambda_{\max}<1$, with~$\lambda_v\ge0$ for random clusters and sampling. In~(5) the graph has~$n$ vertices and~$m$ edges, the open probabilities satisfy~$p_e\ge p_{\min}>0$, and the constants depend only on~$\lambda_{\max}$ and~$p_{\min}$.
\end{abstract}

\tableofcontents
\clearpage

\section{Introduction}\label{sec:intro}

Three properties of a spin system govern the algorithms for it. Zero-freeness of the partition function gives approximate counting by polynomial interpolation~\cite{Barvinok16,PatelRegts17}. Strong spatial mixing (SSM), the decay of the influence of a distant boundary, gives Weitz's algorithm~\cite{Weitz06}. Spectral independence, introduced by Anari, Liu and Oveis Gharan~\cite{ALO20}, bounds the total influence of one variable on all others and gives rapid mixing of local Markov chains. For the ferromagnetic Ising model we derive all three from a single recursion, which updates ratios of partition functions when an edge is inserted, and from its stability: it preserves the right half-plane.

Let~$G=(V,E)$ be a finite simple graph with~$n=|V|$ vertices and~$m=|E|$ edges. Assign each edge~$e\in E$ a real ferromagnetic activity~$\beta_e\ge1$ and each vertex~$v\in V$ a complex field activity~$\lambda_v$, called its field for short, with~$\lambda_v=1$ representing zero external field. The partition function and edge-deletion ratios are
\begin{equation}\label{eq:intro-model}
 Z_G(\vlambda)=\sum_{s\in\{\pm1\}^V}\prod_{v:s_v=-1}\lambda_v\prod_{uv\in E:s_u=s_v}\beta_{uv}\,,\qquad
 P_{G,e}=\frac{Z_{G-e}}{Z_G}\,.
\end{equation}
Pinning spins can introduce zeros inside the Lee--Yang disk, and vertex SSM can fail at low temperatures even on trees (see~\cite{Weitz06} and~\cite[arXiv version, Appendix~B]{SST14}). We follow the edge-deletion approach of Shao and Shi~\cite{shao2025zero}, who instead used~$P_{G,e}$. This ratio leaves every spin free, stays analytic in the disk and telescopes to~$Z_G$. In the Fortuin--Kasteleyn representation~\cite{FK72} with external fields~\cite{CV16,FGW}, where~$p_e=1-\beta_e^{-1}$ and~$0\le\lambda_v\le1$, it is the probability that~$e$ is closed~\cite[Lemma~20]{shao2025zero}. Write~$\kappa_e=(1+\beta_e)/2$ and~$t_e=(\beta_e-1)/(\beta_e+1)=p_e/(2-p_e)$.

\paragraph{A stable recursion.}
Write~$[v]$ on a graph or partition function for negating only the field~$\lambda_v$, which inserts a factor~$s_v$ inside the spin sum~\eqref{eq:intro-model}, and define the magnetization ratio~$M_v(G)=Z_G^{[v]}/Z_G$. Inserting an edge~$f=vy$ with parameter~$t=t_f$ into a graph~$H$ brings in the factor~$\kappa_f(1+ts_vs_y)$. The correlation~$Z_H^{[v,y]}/Z_H$ factors in two ways, by negating~$v$ and~$y$ in either order. Using one factorization in each term, we obtain the split recursion
\begin{equation}\label{eq:intro-Ft}
\begin{gathered}
 M_v(H+f)=F_t(a,b,c,d):=\frac{a}{1+tac}+\frac{tb}{1+tbd}=\frac{1}{a^{-1}+tc}+\frac{t}{b^{-1}+td}\,,\\
 (a,b,c,d)=\bigl(M_v(H),M_y(H),M_y(H^{[v]}),M_v(H^{[y]})\bigr)\,.
\end{gathered}
\end{equation}
Inversion, addition and positive scaling preserve the open right half-plane~$\HH=\{z\in\mathbb{C}:\Rea z>0\}$. Hence, even for independent inputs~$a,b,c,d$,
\begin{equation}\label{eq:stable}
 F_t(\HH^4)\subseteq\HH\qquad\text{for every }t\ge0\,.
\end{equation}
We call a holomorphic map from~$\HH^k$ into~$\HH$ \emph{stable}. \Cref{fig:overview} shows what we derive from~\eqref{eq:stable}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  flow/.style={draw=kept!45,line width=.6pt},
  lbl/.style={font=\small,inner sep=0pt,anchor=base},
  say/.style={font=\footnotesize,text=black!65,inner sep=0pt,anchor=base},
  mesh/.style={draw=black!20,line width=.5pt}]
  \node[fill=kept!8,rounded corners=5pt,inner xsep=14pt,inner ysep=8pt,align=center] (F) at (0,0)
    {\textbf{One stable recursion}\\[3pt] $F_t(\HH^4)\subseteq\HH$};
  \draw[flow] (F.south) -- (0,-1.7);
  \draw[flow] (F.south) .. controls +(0,-.75) and +(0,.75) .. (-5,-1.7);
  \draw[flow] (F.south) .. controls +(0,-.75) and +(0,.75) .. (5,-1.7);
  \begin{scope}[shift={(-6,-3.6)},x=.4cm,y=.4cm]
    \draw[mesh,step=.4cm] (0,0) grid (5,4);
    \draw[cut!30,line width=.9pt] \foreach \x in {1,...,4}{(\x,0) -- (\x,1) (\x,3) -- (\x,4)} \foreach \y in {1,2,3}{(0,\y) -- (1,\y) (4,\y) -- (5,\y)};
    \draw[cut!65,line width=1.3pt] (0,0) rectangle (5,4);
    \foreach \x in {0,...,5}{\fill[cut] (\x,0) circle[radius=1.5pt] (\x,4) circle[radius=1.5pt];}
    \foreach \y in {1,2,3}{\fill[cut] (0,\y) circle[radius=1.5pt] (5,\y) circle[radius=1.5pt];}
    \draw[kept,line width=2pt] (2,2) -- node[above,inner sep=2pt,font=\footnotesize] {$e$} (3,2);
    \foreach \x in {2,3}{\fill[kept] (\x,2) circle[radius=1.5pt];}
  \end{scope}
  \begin{scope}[shift={(0,-2.8)}]
    \fill[kept!8] (0,0) circle[radius=.85];
    \draw[kept,line width=.9pt] (0,0) circle[radius=.85];
    \foreach \a in {28,64,100,140}{\fill[cut] (\a:.85) circle[radius=1.8pt] (-\a:.85) circle[radius=1.8pt];}
  \end{scope}
  \begin{scope}[shift={(4,-3.6)},x=.4cm,y=.4cm]
    \draw[mesh,step=.4cm] (0,0) grid (5,4);
    \draw[cut!30,line width=.9pt] (0,2) -- (1,2) (4,2) -- (5,2) (1,1) rectangle (4,3) (2,0) -- (2,1) (3,0) -- (3,1) (2,3) -- (2,4) (3,3) -- (3,4);
    \draw[cut!65,line width=1.3pt] (1,2) -- (2,2) (3,2) -- (4,2) (2,1) -- (2,3) (3,1) -- (3,3);
    \draw[cut,line width=2pt] (2,2) -- node[above,inner sep=2pt,font=\footnotesize] {$e$} (3,2);
    \foreach \x in {2,3}{\fill[cut] (\x,2) circle[radius=1.5pt];}
  \end{scope}
  \node[lbl] at (-5,-4.25) {\textbf{Spatial mixing}};
  \node[lbl] at (0,-4.25) {\textbf{Lee--Yang zeros}};
  \node[lbl] at (5,-4.25) {\textbf{Spectral independence}};
  \node[say] at (-5,-4.7) {distant changes barely affect~$e$};
  \node[say] at (0,-4.7) {zeros lie on the unit circle};
  \node[say] at (5,-4.7) {$e$ has bounded total effect};
  \draw[flow] (-5,-4.95) .. controls +(0,-.4) and +(0,.4) .. (-2.5,-5.5);
  \draw[flow] (0,-4.95) .. controls +(0,-.4) and +(0,.4) .. (-2.5,-5.5);
  \draw[flow] (5,-4.95) -- (5,-5.5);
  \node[lbl] at (-2.5,-5.9) {\textbf{Deterministic counting}};
  \node[lbl] at (5,-5.9) {\textbf{Optimal mixing and perfect sampling}};
\end{tikzpicture}
\caption{One stable recursion underlies the five results of this paper. On the two sides, red marks what is changed and how far the change is felt.}\label{fig:overview}
\end{figure}

\paragraph{Zero-freeness.}
The same expansion gives~$Z_{H+f}=\kappa_f Z_H(1+tac)$, and~$1+tac=a(a^{-1}+tc)$ does not vanish for~$a,c\in\HH$. As edges are inserted into the edgeless graph, all ratios stay in~$\HH$ by~\eqref{eq:stable}. Hence~$Z_G$ has no zeros in~$\D^V$, where~$\D$ is the open unit disk. This is the Lee--Yang theorem~\cite{LeeYang2}. We also recover the simplicity of the zeros of~$Z_G(z,\ldots,z)$, due to Nishimori and Griffiths~\cite{NG83} (\cref{thm:ly}).

\paragraph{Spatial mixing.}
Shao and Shi~\cite[Theorems~13 and~21]{shao2025zero} established edge-deletion SSM across the Lee--Yang zero-free region, and from it SSM for the random-cluster model on general graphs, via local dependence of coefficients. We derive both from stability, with a relative error bound for~$P_{G,e}$. By the Schwarz--Pick lemma a stable map does not expand the hyperbolic distance of~$\HH$, so an error at a distant boundary cannot grow. The fields make it shrink: multiplying~$\lambda_v$ by~$\omega$ contracts a function of this distance by~$|\omega|$. If all fields have modulus at most~$\lambda_{\max}<1$, then changing fields or activities at distance~$d$ from~$e$ changes~$P_{G,e}$ by relative error~$O_{\lambda_{\max}}(\lambda_{\max}^{d+1})$, at arbitrary degree (\cref{thm:ssm}). The bound transfers to random-cluster edge marginals (\cref{cor:fk}).

\paragraph{Spectral independence.}
For~$0\le\lambda_v\le\lambda_{\max}$ and~$0<p_e<1$, consider the weighted random-cluster law~$\mu$ on open edge sets~$Y\subseteq E$,
\begin{equation}\label{eq:intro-rc}
 \mu(y)\ \propto\ \prod_{e\in y}p_e\prod_{e\notin y}(1-p_e)\prod_{A\in\mathcal{C}(V,y)}\left(1+\prod_{v\in A}\lambda_v\right),
\end{equation}
where~$\mathcal{C}(V,y)$ is the set of connected components. We represent~$Y$ using a hidden parity subgraph~$X\subseteq Y$. Now all messages are positive, and on the positive axis the hyperbolic distance is~$|\log x-\log y|$. We keep the fields fixed and change the edge weights. The identity
\begin{equation}\label{eq:absorb}
 F_t(a,b,c,d)=F_1(a,tb,tc,d)
\end{equation}
shows that a change of~$t$ acts only on the two inputs whose query crosses the edge. With~$\rho=\lambda_{\max}$, stability then gives~$\Cov(X)\preceq\bigl(1+2\rho/(1-\rho)^2\bigr)\diag(\Var X_e)$ at arbitrary degree (\cref{prop:si}). Switching paths between two configurations improves the constant to~$(1+\rho)/(1-\rho)$, which is best possible (\cref{thm:cov}). Since these bounds hold for all positive edge weights, they give entropic independence of~$X$ with the same constants (\cref{cor:entropic}), and they transfer to the influences of~$Y$ (\cref{cor:rc-influence}). Chen and Zhang~\cite[Lemmas~4.1 and~4.4]{CZ} first proved degree-free spectral independence for both laws, with constants of order~$(1-\lambda_{\max})^{-2}$, by a coupling whose number of visited vertices has a geometric tail~\cite[Lemma~4.6 and Propositions~4.7--4.8]{CZ}. The sharp constant is of order~$(1-\lambda_{\max})^{-1}$.

\paragraph{Deterministic counting.}
At bounded degree, truncating the recursion at logarithmic depth gives a deterministic FPTAS for~$Z_G$ when~$|\lambda_v|\le\lambda_{\max}$ for all~$v$ (\cref{thm:algorithm}). Shao and Shi~\cite[Section~3]{shao2025zero} gave a Weitz-type FPTAS for uniform parameters by computing Taylor coefficients of~$P_{G,e}$. We replace the coefficients by scalar recursion. Zero-freeness also gives deterministic counting by polynomial interpolation~\cite{Barvinok16,PatelRegts17,LSS19}.

\paragraph{A Weitz tree for edge ratios.}
Weitz's algorithm~\cite{Weitz06} writes a vertex marginal as the root marginal of a tree of the same model, the self-avoiding walk tree with some leaves pinned, and cuts this tree at logarithmic depth. We show that the edge-deletion ratio has a tree of this kind with free boundary, so that no spin is pinned. For each query edge~$e$ there is one finite Ising tree~$T$ of maximum degree three, with a marked edge~$g$, such that
\begin{equation}\label{eq:intro-tree}
 P_{G,e}=P_{T,g}\,,\qquad \widehat{P}_{G,e}(k)=P_{T_{\le14k+2},g}\quad\text{for every }k\ge0\,,
\end{equation}
where~$\widehat{P}_{G,e}(k)$ is the depth-$k$ estimate of~\cref{thm:algorithm} and~$T_{\le j}$ keeps the vertices within distance~$j$ of~$g$ with their fields and activities (\cref{thm:tree}). Our FPTAS is therefore Weitz's algorithm in its original form: cut a tree of the Ising model and evaluate it from the leaves. The fields and activities of~$T$ are computed from those of~$G$, and all its fields have modulus less than one. The construction reads a tree as a formula. In the magnetization ratio, an edge of the tree multiplies by~$t$ and a negated field inverts, but~\eqref{eq:intro-Ft} also adds. Two copies of each summand supply the addition, and a small head on every call makes a free cut return the value that the truncated recursion prescribes (\cref{sec:tree-proof}).

\paragraph{Optimal mixing and perfect sampling.}
If~$0<p_{\min}\le p_e<1$, then spectral independence and an entropy argument give approximate tensorization of entropy~\cite{CMT15} for~$\mu$. For~$m\ge2$ the single-edge heat bath then mixes to total variation distance~$\eps\le1/4$ in~$\Theta_{p_{\min},\lambda_{\max}}(m\log(m/\eps))$ steps (\cref{thm:mixing}), which is~$\Theta_{p_{\min},\lambda_{\max}}(m\log m)$ at fixed accuracy such as~$\eps=1/4$. With local updates and Wilson's read-once coupling from the past~\cite{Wilson} we obtain an Ising sampler whose output is exact, so no~$\eps$ enters its expected time~$O_{p_{\min},\lambda_{\max}}(n+m\log m)$ (\cref{thm:sampler}), and an FPRAS for~$Z_G$ (\cref{cor:fpras}). All these bounds hold uniformly for all degrees and do not depend on~$\max_e p_e$. Through the comparison of Feng, Guo and Wang~\cite{FGW}, approximate tensorization also bounds the mixing time of the Swendsen--Wang dynamics by~$O_{p_{\min},\lambda_{\max}}(m\log(m\log(2\beta_{\max})/\eps))$ at every degree (\cref{cor:sw}). At bounded degree~$\Delta$ and for uniform~$\beta$ and~$\lambda$, Chen, Ju, Miao, Yin and Zhang~\cite{CJMYZ26} proved the optimal order~$O_{\beta,\lambda,\Delta}(\log n)$.

The new step for mixing is the entropy argument. For spin systems of bounded degree, Chen, Liu and Vigoda~\cite{CLV21} derived approximate tensorization from spectral independence. Chen and Zhang~\cite{CZ} and Feng and Yang~\cite{FY} reveal closed edges at random by the field dynamics of Chen, Feng, Yin and Zhang~\cite{CFYZ21}. The influences of~$Y$ decay with the closed probabilities, as Feng and Yang observed~\cite[Lemma~D.12]{FY}, but for arbitrary functions the entropy loss also involves tilted laws in which closed edges are likely. Both~\cite{CZ} and~\cite{FY} stop when the remaining closed probabilities are of order~$1/\log n$, which costs a power of~$\log n$. We first consider functions whose value rises by at most a bounded factor when an edge closes. Their tilts are bounded, so we can reveal closed edges to the very end with bounded entropy loss (\cref{lem:restricted}). Posterior averages over~$X$ always have this property, and given~$X$ the edges of~$Y$ are independent. This gives tensorization for every function (\cref{lem:posterior,lem:sdpi}). Finally, as in~\cite{ALO21}, once every edge has been updated, the density relative to~$\mu$ is at most~$2^m$ from any start, uniformly in~$\max_e p_e$. The recursion supplies the influence bounds of~\cref{sec:si} and hence the entropic independence of~$X$, uniformly over all positive edge weights.

\paragraph{Related work.}
Regts~\cite{Reg23} deduced SSM for the hard-core model from the absence of zeros, using locality of Taylor coefficients, and Shao and Ye~\cite{SY24} developed this approach for two-spin systems. Chen, Liu and Vigoda~\cite{CLV} deduced spectral independence from stability, in particular for weighted even subgraphs at bounded degree. These arguments start from the zeros of the partition function. We start from the recursion, and zero-freeness is its first consequence.

Guo and Jerrum~\cite{GJ18} proved polynomial mixing for the zero-field random-cluster Metropolis chain. Feng, Guo and Zhang~\cite{FGZ26} sharpened the analysis for the zero-field heat bath and combined it with cut sparsification to sample the Ising model on arbitrary simple graphs in~$\widetilde{O}_\beta(n^2)$ time at fixed accuracy. The table compares single-edge heat-bath bounds for~\eqref{eq:intro-rc} with~$0\le\lambda_v\le\lambda_{\max}<1$ and~$0<p_{\min}\le p_e<1$, where~$\Delta$ is the maximum degree, $p_{\max}=\max_e p_e$, and numbered results from~\cite{FGW,CZ,FY,AJK22,CJMYZ26} refer to the linked preprints.
\begin{center}
\footnotesize
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}l@{\hspace{0.75em}}l@{\hspace{0.75em}}l@{\hspace{0.75em}}l@{}}
\hline
Work & Assumptions & Mixing time & Entropy bound\\
\hline
Feng--Guo--Wang~\cite{FGW} & Bounded~$\Delta$, fixed~$p_{\max}<1$ & $O_{\Delta,p_{\min},p_{\max},\lambda_{\max}}(m\log(m/\eps))$ & $\Delta,p_{\max}$-dep.\\
Chen--Zhang~\cite{CZ} & Any~$\Delta$, $(1-p_{\min})\log n\le c_\lambda$ & $O(m\log m\log(1/\eps))$ & ---\\
Feng--Yang~\cite{FY} & Any~$\Delta$, all-open start & $O_{p_{\min},\lambda_{\max}}\bigl(m(\log n)^{O(1)}\log^2(1/\eps)\bigr)$ & ---\\
\hline
\textbf{This paper} & \textbf{Any~$\boldsymbol{\Delta}$, $\boldsymbol{p_{\min}\le p_e<1}$} & $\boldsymbol{\Theta_{p_{\min},\lambda_{\max}}(m\log(m/\eps))}$ & \textbf{Degree-free}\\
\hline
\end{tabular}
\end{center}
Feng, Guo and Wang~\cite[Lemma~6.1 and Theorem~6.3]{FGW} proved entropy contraction upon forgetting a random edge and optimal-order mixing at bounded degree. Chen and Zhang~\cite[Lemma~3.8]{CZ} allow arbitrary degree with~$c_\lambda=\min\{10^{-7},(1-\lambda_{\max})/27\}$, and for every~$p_{\min}>0$ they gave a near-linear sampler based on field dynamics~\cite[Theorem~1.3]{CZ}. Feng and Yang~\cite[Theorem~1.2]{FY} gave a near-linear bound for the single-edge chain from the all-open state for fixed~$p_{\min}>0$. Their comparison for both extremal states~\cite[Corollary~8.2]{FY} also implies a near-linear bound at fixed accuracy from any start.\footnote{Discard isolated vertices and cap~$p_e$ at~$1-e^{-m}$. By~\eqref{eq:threshold} each extreme has log inverse mass~$O_{p_{\min}}(m^2)$. Thus the comparison and the tilted-chain bound in~\cite[Section~8.2]{FY} bring each extreme within~$1/(16m)$ of stationarity in~$T=m(\log m)^{O(1)}$ steps. In the monotone coupling, the expected difference in open-edge counts is then at most~$1/8$, which bounds the probability that the extremes have not coalesced. Removing the cap changes each update probability by at most~$2e^{-m}$, so the failure probability increases by at most~$4Te^{-m}$.} On subgraphs of fixed-dimensional lattices, Shao and Shi~\cite[Theorem~22]{shao2025zero} obtained~$O(m\log m)$ mixing for edge probabilities bounded away from zero and one, using the spatial mixing argument of Gheissari and Sinclair~\cite{GS24}.

\section{The stable recursion}\label{sec:ly}

We derive the split recursion, check that it is stable, and draw two consequences: zero-freeness, by induction on the edges, and a comparison of two inputs, by the Schwarz--Pick lemma.

Throughout \cref{sec:ly,sec:ssm}, $G=(V,E)$ is a finite simple graph with real edge activities~$\beta_e\ge1$ and complex fields~$\lambda_v\in\D$, unless stated otherwise. Recall~$\kappa_e=(1+\beta_e)/2$, $t_e=(\beta_e-1)/(\beta_e+1)\in[0,1)$, and the partition function~$Z_G(\vlambda)$ from~\eqref{eq:intro-model}. Let~$h(z)=(1-z)/(1+z)$, an involution exchanging~$\HH$ and~$\D$.

\subsection{Inserting an edge}\label{sec:split}

The partition function is affine in each field. Write~$Z_H=A_v+\lambda_v B_v$, where~$A_v$ and~$B_v$ do not depend on~$\lambda_v$. Then~$Z_H^{[v]}=A_v-\lambda_v B_v$. Whenever~$Z_H\ne0$, define the magnetization ratio and, if also~$A_v\ne0$, the spin ratio at~$v$ by
\begin{equation}\label{eq:message}
 M_v(H)=\frac{Z_H^{[v]}}{Z_H}\,,\qquad
 R_v(H)=\frac{\lambda_v B_v}{A_v}=h\bigl(M_v(H)\bigr)\,.
\end{equation}
Multiplying~$\lambda_v$ by~$\omega\in\mathbb{C}$ replaces~$R_v$ by~$\omega R_v$, and hence~$M_v$ by
\begin{equation}\label{eq:scale}
 T_\omega(M_v)=h\bigl(\omega h(M_v)\bigr)\,.
\end{equation}

Now take an edge~$f=vy$ absent from~$H$, put~$t=t_f$, and assume that~$Z_H$, $Z_H^{[v]}$ and~$Z_H^{[y]}$ are nonzero. Set
\begin{equation*}
 (a,b,c,d)=\bigl(M_v(H),M_y(H),M_y(H^{[v]}),M_v(H^{[y]})\bigr)\,.
\end{equation*}
Inserting~$s_v s_y$ by negating the fields at~$v$ and~$y$ in either order gives~$C_H(v,y)=Z_H^{[v,y]}/Z_H=ac=bd$. The edge factor of~$f$ is~$\kappa_f(1+ts_v s_y)$, and multiplying it by~$s_v$ gives~$\kappa_f(s_v+ts_y)$. Summing over spins and dividing by~$Z_H$,
\begin{equation}\label{eq:insert}
 \frac{Z_{H+f}}{Z_H}=\kappa_f(1+tac)\,,\qquad
 \frac{Z_{H+f}^{[v]}}{Z_H}=\kappa_f(a+tb)\,.
\end{equation}
If~$Z_{H+f}\ne0$, we divide the second identity by the first, using~$ac$ in the denominator of~$a$ and~$bd$ in the denominator of~$tb$:
\begin{equation}\label{eq:split}
 M_v(H+f)=F_t(a,b,c,d)=\frac{a}{1+tac}+\frac{tb}{1+tbd}=\frac{1}{a^{-1}+tc}+\frac{t}{b^{-1}+td}\,.
\end{equation}
The inputs~$a$ and~$d$ keep the query at~$v$ after deleting~$f$ (pass), and~$b$ and~$c$ move it to~$y$ (take). Shi~\cite[(2.2)]{Shi26} used an edge-insertion recursion for the correlations~$C_H$ in an FPTAS for the critical zero-field Ising model.

\begin{lemma}[Stability]\label{lem:stable}
For every~$t\ge0$, the map~$F_t$ is holomorphic on~$\HH^4$ and~$F_t(\HH^4)\subseteq\HH$. Moreover, $1+tac\ne0$ for all~$a,c\in\HH$.
\end{lemma}

\begin{proof}
If~$a,c\in\HH$, then~$a^{-1}+tc\in\HH$, since inversion and addition preserve~$\HH$ and~$\Rea(tc)\ge0$. In particular~$1+tac=a(a^{-1}+tc)\ne0$. The same holds for~$b,d$. The last expression in~\eqref{eq:split} is therefore a sum of an element of~$\HH$ and an element of~$\HH\cup\{0\}$.
\end{proof}

The proof does not use~$ac=bd$. Without the split, stability fails: for~$t=1/2$, $a=1$, $b=1-4i$, and~$c=1+4i$, all inputs lie in~$\HH$, yet~$(a+tb)/(1+tac)=(3-4i)/(3+4i)$ has negative real part.

\paragraph{Stable polynomials.}
A polynomial is called~$\HH$-stable if it has no zeros when all its variables lie in~$\HH$. \Cref{lem:stable} says that
\begin{equation*}
 (1+tac)(1+tbd)\bigl(z+F_t(a,b,c,d)\bigr)=z(1+tac)(1+tbd)+a(1+tbd)+tb(1+tac)
\end{equation*}
is~$\HH$-stable in~$(z,a,b,c,d)$. Divided by~$abcd$, this is the monomer-dimer partition function of a path with five vertices, with monomer weights~$c^{-1},a^{-1},z,b^{-1},d^{-1}$ and dimer weights~$t,1,t,t$ in this order. Its stability is thus also an instance of the Heilmann--Lieb theorem~\cite{HL72}.

\subsection{Zero-freeness}\label{sec:ly-proof}

\begin{theorem}[Lee--Yang~\cite{LeeYang2} and Nishimori--Griffiths~\cite{NG83}]\label{thm:ly}
Let~$G=(V,E)$ be a finite simple graph with~$\beta_e\ge1$. For every~$\vlambda\in\D^V$ we have~$Z_G(\vlambda)\ne0$, and~$M_v(G)\in\HH$ for all~$v\in V$. Consequently, all zeros of the univariate polynomial~$p_G(z)=Z_G(z,\ldots,z)$ lie on the unit circle. Moreover, if the edges with~$\beta_e>1$ connect~$V$, then every zero of~$p_G$ is simple.
\end{theorem}

\begin{proof}
We prove the first claim by induction on~$|E|$, for all fields in~$\D^V$ at once. If~$v$ is isolated, then~$Z_G=(1+\lambda_v)Z_{G-v}$, so~$M_v(G)=h(\lambda_v)\in\HH$ as soon as~$Z_G\ne0$. This settles the edgeless graph, where~$Z_G=\prod_{v\in V}(1+\lambda_v)$. Now let~$f=vy$ be any edge of~$G$ and put~$H=G-f$. Negating fields maps~$\D^V$ onto itself, so by the induction hypothesis the four ratios~$a,b,c,d$ are defined and lie in~$\HH$. By~\eqref{eq:insert} and~\cref{lem:stable}, $Z_G=\kappa_f Z_H(1+tac)\ne0$, and then~$M_v(G)=F_t(a,b,c,d)\in\HH$ by~\eqref{eq:split}. Since~$f$ was arbitrary, this covers every vertex with an incident edge.

Reversing all spins gives~$p_G(z)=z^n p_G(1/z)$ for~$z\ne0$, which excludes zeros outside~$\overline{\D}$ and places all zeros of~$p_G$ on the unit circle.

For simplicity of zeros, assume that the edges with~$\beta_e>1$ connect~$V$. Write~$Z_G=A_v+\lambda_v B_v$. On~$\D^V$ we have~$A_v\ne0$, by setting~$\lambda_v=0$, and~$|\lambda_v B_v|<|A_v|$, since~$M_v(G)\in\HH$. The second bound holds for every~$\lambda_v\in\D$, so~$|B_v|\le|A_v|$ on~$\D^V$ and by continuity on~$\overline{\D}^V$. Hence
\begin{equation}\label{eq:boundary}
 |Z_G|\ge(1-|\lambda_v|)|A_v|\qquad\text{on }\overline{\D}^V\,.
\end{equation}
We claim that~$Z_G(\vlambda)\ne0$ whenever~$\vlambda\in\overline{\D}^V$ has at least one coordinate~$|\lambda_v|<1$. Induct on~$|V|$, starting from~$Z_\varnothing=1$. Setting~$s_v=1$ gives~$A_v=(\prod_{w\sim v}\beta_{vw})Z_{G-v}(\vlambda')$, where~$\lambda'_w=\lambda_w/\beta_{vw}$ for neighbors~$w$ of~$v$ and~$\lambda'_w=\lambda_w$ otherwise. Discard edges of activity one. Then~$Z_{G-v}(\vlambda')$ factors over the connected components of~$G-v$. Each component is connected by edges of activity greater than one and contains a neighbor~$w$ of~$v$ with~$\beta_{vw}>1$, hence~$|\lambda'_w|<1$. Applying the induction hypothesis to every component shows~$A_v\ne0$ even when all original fields have modulus one. The claim follows from~\eqref{eq:boundary}. Finally, at any zero~$\zeta$ of~$p_G$, scaling every field to~$r\zeta$ and letting~$r\uparrow1$ yields
\begin{equation*}
 |p'_G(\zeta)|=\lim_{r\uparrow1}\frac{|p_G(r\zeta)|}{1-r}\ge|A_v(\zeta,\ldots,\zeta)|>0\,,
\end{equation*}
so every zero of~$p_G$ is simple.
\end{proof}

The same positivity bounds the spin ratio. In~\eqref{eq:message}, $|B_v|\le|A_v|$ gives
\begin{equation}\label{eq:spin-ratio}
 |R_v(G)|\le|\lambda_v|\qquad\text{on }\D^V\,.
\end{equation}
For a query edge~$e=uv$ in~$G$ with~$H=G-e$, inverting the first identity in~\eqref{eq:insert} expresses the deletion ratio in terms of two messages:
\begin{equation}\label{eq:query}
 P_{G,e}=\frac{1-t_e}{1+t_e M_u(H)M_v(H^{[u]})}\,.
\end{equation}
Only the second message carries the initial sign change~$[u]$. The exact value is symmetric in~$(u,v)$, though a finite-depth truncation can depend on the endpoint order.

That edge insertion preserves nonvanishing also follows from Asano's contraction argument~\cite{Asano70} and from Hinkkanen's composition theorem~\cite{Hin97} (see~\cite[Theorem~8.5 and Remark~8.2]{bb}), and~$\Rea M_v>0$ is the one-spin case of Newman's correlation-ratio inequality~\cite{New74,Sim22}. For the connected-support formulation of the simplicity theorem, see Hou, Jiang and Newman~\cite[Proposition~1]{HJN}. For uniform edge activities Sinclair and Srivastava~\cite{SinSr14} proved a derivative refinement. Compare the short proof of Srivastava and Szegedy~\cite{szegedy}.

\subsection{Comparing two inputs}\label{sec:metric}

Let~$d_\HH$ be the hyperbolic distance of curvature~$-1$ on~$\HH$. With~$u=h(x)$ and~$v=h(y)$ in~$\D$,
\begin{equation*}
 \tanh\frac{d_\HH(x,y)}{2}=\left|\frac{u-v}{1-\bar{u}v}\right|\,,\qquad
 2\sinh\frac{d_\HH(x,y)}{2}=\frac{|x-y|}{\sqrt{\Rea x\,\Rea y}}\,.
\end{equation*}
On the positive real axis~$d_\HH(x,y)=D(x,y):=|\log x-\log y|$. We measure errors by
\begin{equation}\label{eq:disk}
 \chi(x,y)=\tanh\frac{d_\HH(x,y)}{4}
 =\frac{|u-v|}{|1-\bar{u}v|+\sqrt{(1-|u|^2)(1-|v|^2)}}\in[0,1)\,,\qquad
 L(s)=\frac{1+s}{1-s}\,,
\end{equation}
where the second expression for~$\chi$ follows from~$|1-\bar{u}v|^2=|u-v|^2+(1-|u|^2)(1-|v|^2)$ and~$\tanh\frac r2=\tanh r/(1+\sqrt{1-\tanh^2r})$ for~$r\ge0$. Since~$\chi$ is an increasing function of~$d_\HH$, a map that does not expand one does not expand the other.

\begin{lemma}[Comparison of messages]\label{lem:error}
Let~$x,y\in\HH$.
\begin{enumerate}[label=(\alph*)]
 \item \emph{Stable maps do not expand distance.} If~$F:\HH^k\to\HH$ is holomorphic, then for all~$X,Y\in\HH^k$,
 \begin{equation}\label{eq:contraction}
  d_\HH\bigl(F(X),F(Y)\bigr)\le\max_{1\le i\le k}d_\HH(X_i,Y_i)\,.
 \end{equation}
 Inversion and positive real scaling preserve~$d_\HH$.
 \item \emph{Fields contract.} For~$|\omega|\le1$,
 \begin{equation*}
  \chi\bigl(T_\omega(x),T_\omega(y)\bigr)\le|\omega|\,\chi(x,y)\,,\qquad
  d_\HH\bigl(T_\omega(x),T_\omega(y)\bigr)\le|\omega|\,d_\HH(x,y)\,.
 \end{equation*}
 \item If~$\chi(x,y)\le s<1$, then~$|y/x-1|\le L(s)^2-1$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part~(a).} Let~$r\in[0,1)$ satisfy~$2\operatorname{arctanh}r=\max_i d_\HH(X_i,Y_i)$. For each~$i$ there is a holomorphic map~$\varphi_i:\D\to\HH$ with~$\varphi_i(0)=X_i$ and~$\varphi_i(r)=Y_i$. Indeed, an isometry from~$\D$ to~$\HH$ taking~$0$ to~$X_i$ takes some point of modulus at most~$r$ to~$Y_i$, and we precompose it with multiplication by a constant of modulus at most one. Then~$\zeta\mapsto F(\varphi_1(\zeta),\ldots,\varphi_k(\zeta))$ maps~$\D$ holomorphically into~$\HH$. By the Schwarz--Pick lemma its values at~$0$ and~$r$ are at distance at most~$2\operatorname{arctanh}r$. This is~\eqref{eq:contraction}. Inversion and positive scaling are automorphisms of~$\HH$.

\emph{Part~(b).} Put~$q=|\omega|$. Replacing~$(u,v)$ by~$(\omega u,\omega v)$ in~\eqref{eq:disk} multiplies the numerator by~$q$. The first term of the denominator decreases by at most~$(1-q^2)|uv|$, while the second increases by at least that amount by Cauchy--Schwarz applied to~$(\sqrt{1-|u|^2},\sqrt{1-q^2}|u|)$ and the analogous vector for~$v$. This proves the first inequality. The second follows because~$d_\HH=4\operatorname{arctanh}\chi$ and~$\operatorname{arctanh}$ is increasing and convex on~$[0,1)$ and vanishes at zero.

\emph{Part~(c).} Put~$\delta=2\sinh(d_\HH(x,y)/2)$. Since~$\delta=4\chi/(1-\chi^2)$ is increasing in~$\chi$, we have~$\delta\le4s/(1-s^2)=L(s)-L(s)^{-1}$. With~$\alpha=\sqrt{|y/x|}$, the bounds~$\Rea x\le|x|$ and~$\Rea y\le|y|$ give~$\alpha^2-1\le|y/x-1|\le\alpha\delta$, whence~$\alpha\le L(s)$ and~$|y/x-1|\le\alpha\delta\le L(s)^2-1$.
\end{proof}

Part~(a) is the contraction property of the Kobayashi distance~\cite{Kob98}. Stability alone gives no decay. All decay below comes from part~(b), that is, from fields of modulus less than one.

\section{Strong spatial mixing}\label{sec:ssm}

Shao and Shi~\cite[Theorems~13 and~21]{shao2025zero} proved additive SSM for edge-deletion ratios and random-cluster marginals on general graphs. We bound the relative error by running the recursion on two instances of the model that differ only far from the query edge. By stability the error at the root is at most the largest error at the leaves. A pass leaves the query at the same vertex and a take can return to a visited vertex, so we use the contraction of~\cref{lem:error}(b) only on the first visit to each vertex. Erasing stationary steps and loops then replaces any sum over walks by a single maximum over simple paths.

\begin{theorem}[Degree-free edge-deletion SSM]\label{thm:ssm}
On a finite simple graph~$G=(V,E)$, consider two ferromagnetic Ising instances with complex fields~$\vlambda,\vlambda'\in\D^V$ and the same activity~$\beta_e\ge1$ on~$e=uv$, representing any missing edge by activity one. Let~$B\subseteq V$ contain every vertex with~$\lambda_w\ne\lambda'_w$ and both endpoints of every edge with different activities. Set
\begin{equation}\label{eq:xi}
 \rho_w=\max\{|\lambda_w|,|\lambda'_w|\}\,,\qquad
 \xi=\max_{\gamma:\{u,v\}\to B}\ \prod_{w\in\gamma}\rho_w\,,
\end{equation}
where the maximum is over simple paths in~$G-e$ (including both endpoints and allowing length-zero paths), with the empty maximum set to zero. Then
\begin{equation}\label{eq:ssm}
 \left|\frac{P'_{G,e}}{P_{G,e}}-1\right|\le L(\xi)^4-1\,.
\end{equation}
In particular, if~$\rho_w\le\lambda_{\max}<1$ for all~$w$ and~$B$ lies at graph distance~$d$ from~$\{u,v\}$ in~$G-e$, then~$\xi\le\lambda_{\max}^{d+1}$ and the relative error is~$O_{\lambda_{\max}}(\lambda_{\max}^{d+1})$, uniformly in the maximum degree and in all edge activities.
\end{theorem}

\begin{proof}
Compare the two instances in each root call of~\eqref{eq:query}. For each~$w\notin B$, fix~$q_w\in(\rho_w,1)$. Expand the two messages in parallel along the same edge choices:
\begin{itemize}
 \item At the first query of~$w\notin B$ along a branch, divide its current field by~$q_w$ in both instances (retaining this rescaled field in all descendants), expand with~$F_t$ in~\eqref{eq:split}, and apply~$T_{q_w}$ from~\eqref{eq:scale} to restore the original field.
 \item At any later query of~$w\notin B$ on the same branch, apply~$F_t$ directly without rescaling.
 \item Stop a branch as soon as it reaches a vertex~$y\in B$, or an isolated vertex outside~$B$.
\end{itemize}
Because later sign changes preserve moduli, all fields remain in~$\D$. Outside~$B$, all incident edges have equal activities in the two instances, so both instances take the same edge deletions and sign changes; an isolated vertex outside~$B$ produces identical messages and zero error.

When a branch first queries~$y\in B$, only sign changes have acted at~$y$, so both spin ratios have modulus at most~$\rho_y$ by~\eqref{eq:spin-ratio}. For any~$r\in(\rho_y,1)$, dividing both spin ratios by~$r$ leaves them in~$\D$; since~$\chi<1$ on~$\HH$, applying~\cref{lem:error}(b) with~$\omega=r$ shows that the original magnetizations have~$\chi$-error at most~$r$. Letting~$r\downarrow\rho_y$ gives boundary~$\chi$-error at most~$\rho_y$.

Each expansion deletes an edge, so the recursion terminates finitely. Since~$F_t$ is stable, \cref{lem:error}(a)--(b) bounds the~$\chi$-error at either root by the maximum, over branches reaching~$B$, of the product of~$\rho_y$ at the terminal vertex~$y\in B$ and the factors~$q_w$ for the distinct vertices~$w\notin B$ visited earlier on that branch (or~$0$ if no branch reaches~$B$). Because every step either stays at the current vertex or crosses a deleted edge in~$G-e$, erasing stationary steps and loops extracts a simple path~$\gamma$ from~$\{u,v\}$ to~$B$ in~$G-e$. Dropping factors outside~$\gamma$ only increases the product. Letting~$q_w\downarrow\rho_w$ in this finite maximum bounds both root~$\chi$-errors by~$\xi$. It remains to pass from messages to~$P_{G,e}$. By~\eqref{eq:query} we have~$P_{G,e}=(1-t_e)/(1+t_eac)$ with~$a,c$ the two root messages, and~$1+t_eac=a(a^{-1}+t_ec)$. By~\cref{lem:error}(a) both factors have~$\chi$-error at most~$\xi$, and by~\cref{lem:error}(c) they have relative error at most~$L(\xi)^2-1$ in either direction. The elementary inequality
\begin{equation}\label{eq:product}
 \left|\prod_i(1+z_i)-1\right|\le\prod_i(1+|z_i|)-1
\end{equation}
yields~\eqref{eq:ssm}.
\end{proof}

Here~$L(s)^4-1=8s(1+s^2)/(1-s)^4$. The path maximum also records exact screening: if every simple path from~$\{u,v\}$ to~$B$ in~$G-e$ meets a vertex with~$\lambda_w=\lambda'_w=0$, then~$\xi=0$ and~$P'_{G,e}=P_{G,e}$. Replacing~$\beta_e$ by a common activity~$\hat\beta\ge1$ multiplies~$Z_G$ by~$\frac{1+\hat\beta}{1+\beta_e}\,\frac{a^{-1}+\hat tc}{a^{-1}+t_ec}$, where~$\hat t=(\hat\beta-1)/(\hat\beta+1)$, and the same comparison bounds the relative error of this factor by~$L(\xi)^4-1$. If~$\rho_w\le\lambda_{\max}<1$ for all~$w$, then~$a^{-1}$ and~$c$ have real part at least~$1/L(\lambda_{\max})$ and modulus at most~$L(\lambda_{\max})$, so the factor has modulus at most~$(\hat\beta/\beta_e)L(\lambda_{\max})^2$. For bounded~$\hat\beta/\beta_e$ this recovers the additive bound of~\cite[Theorem~13]{shao2025zero}.

For~$0\le\lambda_v\le\lambda_{\max}<1$, the closed-edge identity~\cite[Lemma~20]{shao2025zero} transfers the path bound to random-cluster marginals.

\begin{corollary}[Degree-free random-cluster SSM]\label{cor:fk}
Consider the random-cluster distribution~\eqref{eq:intro-rc} with~$0\le\lambda_v\le\lambda_{\max}<1$ and~$0\le p_f\le1$. Let~$\sigma,\tau$ be two positive-probability partial edge configurations leaving~$e=uv$ unassigned, and let~$B$ be the set of endpoints of edges assigned differently under~$\sigma$ and~$\tau$ (counting unassigned as a third state). With~$\rho_w=\lambda_w$ in~\eqref{eq:xi},
\begin{equation*}
 \bigl|\PP(e\notin Y\mid\sigma)-\PP(e\notin Y\mid\tau)\bigr|\le L(\xi)^4-1\,.
\end{equation*}
\end{corollary}

\begin{proof}
First assume~$p_f<1$ for all~$f\in E$ and set~$\beta_f=(1-p_f)^{-1}$. Dividing each Ising edge weight by~$\beta_f$ gives~$(1-p_f)+p_f\one_{\{s_x=s_y\}}$; expanding the product over~$E$ and summing spins constant on each connected component of open edges reproduces~\eqref{eq:intro-rc}. Selecting~$1-p_e$ at~$e$ leaves the numerator~$Z_{G-e}$ with the same global factor~$\prod_f\beta_f$, so~$\PP(e\notin Y)=P_{G,e}$.

Conditioning on~$\sigma$ or~$\tau$ sets the fixed edges to~$p_f\in\{0,1\}$. Replacing every~$p_f=1$ by~$1-\eps$ gives two Ising instances with~$B$ as in~\cref{thm:ssm}, so the difference of probabilities is bounded by the relative error~$L(\xi)^4-1$ times a probability at most~$1$. Letting~$\eps\downarrow0$ preserves positivity of the normalizer in~\eqref{eq:intro-rc} and gives the stated bound.
\end{proof}

\section{Spectral independence}\label{sec:si}

We keep the fields fixed and change the edge weights. All messages are now positive, so~\cref{lem:error} applies with the distance~$D(x,y)=|\log x-\log y|$. Spectral independence asks how much one edge influences all others in total, and this influence is a derivative of messages in the log weights. Chen, Liu and Vigoda~\cite{CLV} bounded it for weighted even subgraphs at bounded degree, and Chen and Zhang~\cite[Lemmas~4.1 and~4.4]{CZ} gave degree-free bounds for the subgraph and random-cluster laws. Here a degree-free bound follows from stability. Path switching then gives the sharp constant and bounds the influence beyond each distance.

Throughout this section~$0\le\lambda_v\le\rho=\lambda_{\max}<1$ and~$\eta_v=h(\lambda_v)=(1-\lambda_v)/(1+\lambda_v)\in[(1-\rho)/(1+\rho),1]$.

\subsection{The hidden parity subgraph}\label{sec:hidden}

We use the subgraph representation of Jerrum and Sinclair~\cite{JS93}, based on van der Waerden's high-temperature expansion~\cite{vdW}. Feng, Guo and Wang~\cite[Lemma~3.2]{FGW} extended the even-subgraph coupling of Grimmett and Janson~\cite{GJ09} to external fields. For~$t\in(0,\infty)^E$, define the parity-subgraph law~$\nu_t$ on subsets~$x\subseteq E$ by
\begin{equation}\label{eq:parity}
 \nu_t(x)\ \propto\ \prod_{e\in x}t_e\prod_{v\in V}\eta_v^{\one\{\deg_x(v)\text{ odd}\}}\,.
\end{equation}
For~$t_e=p_e/(2-p_e)$, draw~$X\sim\nu_t$ and form~$Y\supseteq X$ by independently adding each edge~$e\notin X$ with probability~$t_e$. The joint weight of~$x\subseteq y$ is proportional to
\begin{equation}\label{eq:joint}
 \prod_{e\in y}t_e\prod_{e\notin y}(1-t_e)\prod_{v\in V}\eta_v^{\one\{\deg_x(v)\text{ odd}\}}\,.
\end{equation}
On each connected component~$A$ of~$(V,y)$, every even-sized subset of~$A$ occurs as the odd-degree set of exactly~$2^{|y[A]|-|A|+1}$ subgraphs~$x\subseteq y[A]$ (fix edges outside a spanning tree and solve uniquely from the leaves). Summing the parity weights over~$x\subseteq y[A]$ yields
\begin{equation*}
 2^{|y[A]|-|A|}\prod_{v\in A}(1+\eta_v)\left(1+\prod_{v\in A}\lambda_v\right).
\end{equation*}
Since~$2t_e/(1-t_e)=p_e/(1-p_e)$, the marginal law of~$Y$ is exactly~$\mu$ in~\eqref{eq:intro-rc}. Given~$X$, the edges of~$Y$ are conditionally independent. Given~$Y=y$, the posterior~$\pi_y=\mathcal{L}(X\mid Y=y)$ is the parity law~\eqref{eq:parity} on the graph~$(V,y)$ with unit edge weights.

\paragraph{No stability in the edge variables.}
Chen, Liu and Vigoda~\cite{CLV} obtain spectral independence from zero-free regions of a generating polynomial. For~$\nu_t$ this polynomial is not~$\HH$-stable in the edge weights. On a triangle with all fields~$1/2$ and all weights~$z$ it equals
\begin{equation*}
 1+\tfrac13z+\tfrac13z^2+z^3=(1+z)\bigl(z^2-\tfrac23z+1\bigr)
\end{equation*}
and vanishes at~$z=(1\pm2\sqrt2\,i)/3\in\HH$. We use stability of the recursion instead, whose variables are messages.

\subsection{Spectral independence from stability}\label{sec:diff}

Tilting the posterior~$\pi_y$ in~\cref{sec:mixing} produces arbitrary positive weights, including weights greater than one. We also allow each vertex to have a prescribed degree parity~$\tau_v\in\{0,1\}$. Let~$\nu_t^\tau$ normalize the summands in
\begin{equation}\label{eq:targets}
 Q_G^\tau(t)=\sum_{z\subseteq E}\prod_{f\in z}t_f
 \prod_{x\in V}\eta_x^{\one\{\deg_z(x)\not\equiv\tau_x\pmod 2\}}\,,
 \qquad M_v^\tau(G,t)=\frac{Q_G^{\tau\oplus\one_v}(t)}{Q_G^\tau(t)}\,.
\end{equation}
Here~$\one_v$ flips the target at~$v$, and~$\nu_t^0=\nu_t$. Expanding the edge factors shows that~$Q_G^\tau(t)$ equals
\begin{equation*}
 \frac{1}{\prod_x(1+\lambda_x)}
 \sum_{s\in\{\pm1\}^V}\prod_{x:s_x=-1}\bigl((-1)^{\tau_x}\lambda_x\bigr)
 \prod_{ij\in E}(1+t_{ij}s_i s_j)\,.
\end{equation*}
Thus~$M_v^\tau$ is the message~\eqref{eq:message} at signed fields~$(-1)^{\tau_x}\lambda_x$. The identities~\eqref{eq:scale} and~\eqref{eq:split} hold for all~$t_f>0$, since every denominator in~\eqref{eq:targets} is positive.

For~$S\subseteq E$ let~$B$ be the set of endpoints of~$S$. As in~\eqref{eq:xi}, write
\begin{equation*}
 \xi_v^G(B)=\max_{\gamma:v\to B}\prod_{x\in\gamma}\lambda_x
\end{equation*}
over simple paths in~$G$ including both endpoints, with empty maxima zero. For two weight vectors~$t,t'$ put~$\ell_f=|\log t'_f-\log t_f|$.

\begin{proposition}[Spectral independence from stability]\label{prop:si}
Let~$t,t'\in(0,\infty)^E$ differ only on~$S$, and let~$\ell=\max_{f\in S}\ell_f$. For all targets~$\tau$ and all~$v\in V$,
\begin{equation}\label{eq:si-stable}
 D\bigl(M_v^\tau(G,t),M_v^\tau(G,t')\bigr)\le\frac{\ell\,\xi_v^G(B)}{(1-\rho)^2}\,.
\end{equation}
Consequently, if~$X\sim\nu_t^\tau$, $e=uv\in E$, $S\subseteq E\setminus\{e\}$, and~$H=G-e$, then
\begin{equation}\label{eq:si-row}
 \sum_{f\in S}\frac{|\Cov(X_e,X_f)|}{\Var X_e}\le\frac{\xi_u^H(B)+\xi_v^H(B)}{(1-\rho)^2}\,,\qquad
 \Cov(X)\preceq\left(1+\frac{2\rho}{(1-\rho)^2}\right)\diag(\Var X_e)\,.
\end{equation}
\end{proposition}

\begin{proof}
By~\eqref{eq:absorb} and~\cref{lem:error}(a) for the stable map~$F_1$, the log distance between the outputs of a split at~$f$ is at most
\begin{equation}\label{eq:move-cost}
 \max\{D_a,D_d,D_b+\ell_f,D_c+\ell_f\}\,,
\end{equation}
where~$D_i$ is the log distance between the two messages at input~$i$. Only the two inputs crossing~$f$ incur~$\ell_f$.

Follow a maximizing branch as in the proof of~\cref{thm:ssm}, continuing through~$B$ until isolation. On the first visit to~$x$ divide its field by some~$q_x\in(\lambda_x,1)$ and restore it by~$T_{q_x}$, then let~$q_x\downarrow\lambda_x$ in the finite maximum over branches. By~\cref{lem:error}(b), each crossing in~$S$ contributes at most~$\ell$ times the product of the fields at the distinct vertices visited up to and including departure. Through the first visit to~$B$ this product is at most~$\xi_v^G(B)$ by loop erasure. Number the visited vertices of~$B$ in order of first appearance. For a crossing in~$S$ whose later endpoint has index~$j\ge2$, at least~$j-1$ vertices of~$B$ have been visited at departure, and all but the first contribute a further factor at most~$\rho$ each. At most~$j-1$ crossings have this index, since the graph is simple and each crossed edge is deleted. Summing~$\ell\,\xi_v^G(B)\sum_{j\ge2}(j-1)\rho^{j-2}$ gives~\eqref{eq:si-stable}.

The marginal odds of~$X_e$ are~$t_eC_e$, with
\begin{equation}\label{eq:odds}
 C_e=\frac{Q_H^{\tau\oplus\one_u\oplus\one_v}}{Q_H^\tau}
 = M_u^\tau(H,t)M_v^{\tau\oplus\one_u}(H,t)\,.
\end{equation}
Differentiating the finite sums defining the odds gives
\begin{equation}\label{eq:log-influence}
 \frac{\partial}{\partial\log t_f}\log\frac{\PP(X_e=1)}{\PP(X_e=0)}
 =\E[X_f\mid X_e=1]-\E[X_f\mid X_e=0]
 =\frac{\Cov(X_e,X_f)}{\Var X_e}\,.
\end{equation}
Apply~\eqref{eq:si-stable} to both factors of~$C_e$ and differentiate along the signs of these quantities on~$S$. This proves the first bound in~\eqref{eq:si-row}. For~$S=E\setminus\{e\}$ it bounds every absolute row sum of~$\Sigma^{-1}\Cov(X)$ by~$1+2\rho/(1-\rho)^2$, where~$\Sigma=\diag(\Var X_e)$ has positive entries. Similarity to~$\Sigma^{-1/2}\Cov(X)\Sigma^{-1/2}$ proves the second.
\end{proof}

For edge weights at most one, the coupling of Chen and Zhang leads to the same constant: the geometric tail in the proof of~\cite[Lemma~4.6]{CZ} gives~$\sum_{k\ge1}k\rho^k=\rho/(1-\rho)^2$ for each endpoint of~$e$.

\subsection{The sharp constant}\label{sec:si-sharp}

A split at one edge leaves the current vertex in the graph, and a branch can return to it without a further contraction. This costs the second factor~$(1-\rho)^{-1}$ in~\eqref{eq:si-stable}. We avoid return visits by expanding all edges at the current vertex and deleting it.

\begin{lemma}[Comparison along a simple path]\label{lem:vertex-comparison}
In the setting of~\cref{prop:si},
\begin{equation}\label{eq:vertex-comparison}
 D\bigl(M_v^\tau(G,t),M_v^\tau(G,t')\bigr)
 \le\frac{\ell\,\xi_v^G(B)}{1-\rho}\,.
\end{equation}
\end{lemma}

\begin{proof}
An isolated vertex has zero error. Otherwise expand all edges incident to~$v$ before taking the ratio. For a chosen set~$R$ of these edges, let~$\tau_R$ be the restriction of~$\tau$ to~$G-v$ with the other endpoint of each edge in~$R$ flipped. Write
\begin{equation*}
 W_t(R)=\Bigl(\prod_{f\in R}t_f\Bigr) Q_{G-v}^{\tau_R}(t)\,.
\end{equation*}
Let~$A_i$ sum~$W_t(R)$ over~$|R|\equiv\tau_v+i\pmod 2$ for~$i=0,1$. Both sums are positive. Restoring the penalty at~$v$ gives
\begin{equation}\label{eq:restore-vertex}
 M_v^\tau(G,t)=\frac{\eta_v A_0+A_1}{A_0+\eta_v A_1}=T_{\lambda_v}(A_1/A_0)\,.
\end{equation}

\emph{Switching a path.}
We adapt the switching argument of Griffiths, Hurst and Sherman~\cite{GHS}, developed for random currents by Aizenman~\cite{Aiz}.
Draw independent full configurations~$X_0,X_1$ from the two classes with normalizers~$A_0,A_1$, omitting the penalty at~$v$. The symmetric difference~$X_0\triangle X_1$ has odd degree at~$v$. Its component there contains another odd vertex. Choose a simple path from~$v$ to such a vertex using only the symmetric difference and a fixed ordering. Exchange the memberships of the two configurations along the path.

The exchange preserves the symmetric difference, so it is an involution. It preserves the product of the edge weights and the internal parities. At the far endpoint the two parities were opposite and are interchanged, preserving the product of their penalties. Thus the exchange preserves the product weight and reverses the classes at~$v$. The incident sets of the first configuration before and after the exchange therefore couple the laws~$W_t/A_0$ and~$W_t/A_1$ on their respective classes. Call these sets~$R_0,R_1$. They differ only on the first edge~$f=vu$ of the path.

\emph{Comparing the two weights.}
Put~$r(R)=W_{t'}(R)/W_t(R)$ and let~$A'_i$ be the sums at~$t'$. Then
\begin{equation*}
 \frac{A'_1/A'_0}{A_1/A_0}=\frac{\E[r(R_1)]}{\E[r(R_0)]}\,.
\end{equation*}
This ratio lies between the extreme values of~$r(R_1)/r(R_0)$ in the coupling. With~$R=R_0\cap R_1$, the latter ratio or its reciprocal is
\begin{equation*}
 \frac{r(R\cup\{f\})}{r(R)}
 =\frac{t'_f}{t_f}\frac{M_u^{\tau_R}(G-v,t')}{M_u^{\tau_R}(G-v,t)}\,.
\end{equation*}
By~\eqref{eq:restore-vertex} and~\cref{lem:error}(b), the log distance at~$v$ is at most~$\lambda_v$ times the maximum of~$\ell_f$ plus the log distance at~$u$ on~$G-v$. Iterating gives a simple path. At the first crossing in~$S$ the product through departure is at most~$\xi_v^G(B)$. Each later crossing adds at least one new vertex, giving the geometric sum in~\eqref{eq:vertex-comparison}.
\end{proof}

\begin{theorem}[Sharp spectral independence of the parity law]\label{thm:cov}
Let~$X\sim\nu_t^\tau$ for any~$t\in(0,\infty)^E$ and any~$\tau$. For~$e=uv$ and~$S\subseteq E\setminus\{e\}$, let~$H=G-e$ and let~$B$ be the set of endpoints of~$S$. Then
\begin{equation}\label{eq:influence-tail}
 \sum_{f\in S}\frac{|\Cov(X_e,X_f)|}{\Var X_e}
 \le\frac{\xi_u^H(B)+\xi_v^H(B)}{1-\rho}
 \le\frac{2\rho^{d+1}}{1-\rho}
\end{equation}
for every integer~$d\ge0$ such that~$B$ is at distance at least~$d$ from~$\{u,v\}$ in~$H$. In particular,
\begin{equation}\label{eq:cov}
 \Cov(X)\preceq K\diag(\Var X_e)\,,\qquad
 K=\frac{1+\lambda_{\max}}{1-\lambda_{\max}}\,.
\end{equation}
Both the distance bound and~$K$ are best possible uniformly over finite graphs.
\end{theorem}

\begin{proof}
Use~\eqref{eq:vertex-comparison} in place of~\eqref{eq:si-stable} in the proof of~\cref{prop:si}. The row sums are now at most~$1+2\rho/(1-\rho)=K$.

For sharpness take an~$m$-edge path with~$t_f=1$, $\tau=0$, endpoint fields zero and interior fields~$\rho$. Each change between consecutive edge bits contributes a factor~$h(\rho)$. Thus the bits form a stationary symmetric Markov chain with flip probability~$h(\rho)/(1+h(\rho))=(1-\rho)/2$. Its correlation matrix is~$(\rho^{|i-j|})_{i,j=1}^m$. The Rayleigh quotient of the constant vector tends to~$1+2\sum_{k\ge1}\rho^k=K$. For a central edge and all other edges at endpoint distance at least~$d$, the sum in~\eqref{eq:influence-tail} tends to~$2\sum_{k\ge d+1}\rho^k$.
\end{proof}

Whether stability alone gives the constant~$K$, without switching, is open.

\paragraph{Entropic independence.}
The bounds above hold for all positive edge weights, that is, for every exponential tilt of~$\nu_t^\tau$. This gives an inequality for the entropy of an arbitrary function, called entropic independence by Anari et al.~\cite{AJK22}. By~\cite[Proposition~31]{AJK22} it follows from a covariance bound under all tilts, with the same constant. Feng and Yang~\cite[Appendix~D.2]{FY} derived it for random clusters from the coupling of Chen and Zhang. We include a short direct proof.

\begin{corollary}[Sharp entropic independence]\label{cor:entropic}
Let~$X\sim\nu_t^\tau$ for any~$t\in(0,\infty)^E$ and any~$\tau$. Every~$f\ge0$ on~$2^E$ satisfies
\begin{equation}\label{eq:entropic}
 \sum_{e\in E}\Ent\bigl(\E[f(X)\mid X_e]\bigr)\le K\Ent f(X)\,.
\end{equation}
The constant~$K$ is best possible uniformly over finite graphs.
\end{corollary}

\begin{proof}
By continuity and scaling we may assume~$f>0$ and~$\E f(X)=1$. Let~$\widehat{\nu}=f\nu_t^\tau$, and let~$q_e$ and~$r_e$ be the probabilities of~$X_e=1$ under~$\nu_t^\tau$ and~$\widehat{\nu}$. Write~$\mathrm{Ber}(s)$ for the Bernoulli law with mean~$s$. Then~\eqref{eq:entropic} reads
\begin{equation*}
 J(r)\le K D_{\mathrm{KL}}(\widehat{\nu}\Vert\nu_t^\tau)\,,\qquad
 J(s)=\sum_{e\in E}D_{\mathrm{KL}}\bigl(\mathrm{Ber}(s_e)\Vert\mathrm{Ber}(q_e)\bigr)\,.
\end{equation*}
Let~$\Lambda(u)=\log\E e^{\langle u,X\rangle}$ and let~$\Lambda^*(s)=\sup_u\{\langle u,s\rangle-\Lambda(u)\}$ be its Legendre transform. The Gibbs variational formula gives~$D_{\mathrm{KL}}(\widehat{\nu}\Vert\nu_t^\tau)\ge\Lambda^*(r)$, so it suffices to show~$J\le K\Lambda^*$ on~$(0,1)^E$.

Every subset of~$E$ has positive probability, so~$\nabla\Lambda$ maps~$\mathbb{R}^E$ diffeomorphically onto~$(0,1)^E$. At~$s=\nabla\Lambda(u)$ the Hessian of~$\Lambda^*$ is the inverse of the covariance matrix of~$X$ under the parity law with weights~$t_ee^{u_e}$ and targets~$\tau$, whose edge marginals are~$s_e$. By~\eqref{eq:cov},
\begin{equation*}
 \nabla^2\Lambda^*(s)\succeq\frac1K\diag\Bigl(\frac{1}{s_e(1-s_e)}\Bigr)=\frac1K\nabla^2J(s)\,.
\end{equation*}
Both~$\Lambda^*$ and~$J$ vanish at~$s=q$ together with their gradients. Integrating twice along the segment from~$q$ to~$r$ proves~$\Lambda^*(r)\ge J(r)/K$.

For sharpness take~$f=1+\eps\sum_eX_e$ on the path in the proof of~\cref{thm:cov} and let~$\eps\to0$. With~$R=(\rho^{|i-j|})_{i,j=1}^m$, the ratio of the two sides of~\eqref{eq:entropic} without the factor~$K$ tends to~$\|R\mathbf{1}\|_2^2/\langle\mathbf{1},R\mathbf{1}\rangle$, which tends to~$K$ as~$m\to\infty$.
\end{proof}

Using~\eqref{eq:si-row} in place of~\eqref{eq:cov}, stability alone gives~\eqref{eq:entropic} with constant~$1+2\rho/(1-\rho)^2$.

\begin{corollary}[Random-cluster influences]\label{cor:rc-influence}
For~$Y$ with law~\eqref{eq:intro-rc}, let~$0<p_f<1$, $t_f=p_f/(2-p_f)$, and~$X\sim\nu_t^0$. With the fields and~$e,S,H,B,d$ as in~\cref{thm:cov},
\begin{equation}\label{eq:rc-tail}
 \sum_{f\in S}\frac{|\Cov(Y_e,Y_f)|}{\Var Y_e}
 \le\frac12\sum_{f\in S}(1-t_f)\frac{|\Cov(X_e,X_f)|}{\Var X_e}
 \le\frac{\xi_u^H(B)+\xi_v^H(B)}{2(1-\rho)}
 \le\frac{\rho^{d+1}}{1-\rho}\,.
\end{equation}
\end{corollary}

\begin{proof}
Feng and Yang~\cite[Lemma~D.12]{FY} exploited the factor~$1-t_f$ in a coupling bound. Here it enters an exact covariance identity. At~$\tau=0$ the factor~$C_e$ in~\eqref{eq:odds} equals the spin correlation on~$H$, so~$0<C_e\le1$. By~\eqref{eq:query} the odds for~$Y_e$ are~$t_e(1+C_e)/(1-t_e)$. The log edge parameter of~$Y$ is~$\theta_f=\log(p_f/(1-p_f))=\log(2t_f/(1-t_f))$. Differentiating the log odds in~$\theta_f$ as in~\eqref{eq:log-influence} gives, for~$f\ne e$,
\begin{equation*}
 \frac{\Cov(Y_e,Y_f)}{\Var Y_e}
 =\frac{C_e}{1+C_e}(1-t_f)\,\frac{\Cov(X_e,X_f)}{\Var X_e}\,.
\end{equation*}
Use~$C_e/(1+C_e)\le1/2$ and~\eqref{eq:influence-tail}.
\end{proof}
\section{Deterministic counting}\label{sec:counting}

Liu, Sinclair and Srivastava~\cite{LSS19} obtained a bounded-degree FPTAS by interpolation~\cite{Barvinok16,PatelRegts17} at a common complex field off the unit circle, and Li and Yang~\cite[Lemma~5.1]{LiYang26} treated nonuniform nonzero fields in a fixed subdisk with a common interaction. Shao and Shi~\cite[Section~3]{shao2025zero} computed Taylor coefficients of edge-deletion ratios on self-avoiding walk trees, without using SSM. We truncate~$F_t$ directly. This needs a contraction at every step, including passes and return visits, so at maximum degree~$\Delta$ we divide the current field by a fixed~$q$ with~$q^\Delta\ge\lambda_{\max}$ before every expansion.

\subsection{An FPTAS by direct truncation}\label{sec:algorithm}

\begin{theorem}[FPTAS by direct truncation]\label{thm:algorithm}
Fix~$\Delta\ge1$ and~$0<\lambda_{\max}<1$. Let~$G$ have~$n$ vertices, $m$ edges, maximum degree at most~$\Delta$, activities~$\beta_e\ge1$, and complex fields~$|\lambda_v|\le\lambda_{\max}$. Fix a rational~$q\in(0,1)$ with~$q^\Delta\ge\lambda_{\max}$, depending only on~$\Delta,\lambda_{\max}$. The depth-$k$ edge scan below satisfies, for every~$k\ge0$,
\begin{equation}\label{eq:cost}
 \left|\frac{\widehat{P}_{G,e}(k)}{P_{G,e}}-1\right|\le L(q^{k+1})^4-1\,,\qquad
 \left|\frac{\widehat{Z}_G(k)}{Z_G}-1\right|\le L(q^{k+1})^{4m}-1\,.
\end{equation}
Computing~$\widehat{Z}_G(k)$ takes~$O_\Delta(n+m4^k)$ arithmetic operations. For a suitable such~$q$, taking~$k=O(\Delta\log(2m/\eps)/(1-\lambda_{\max}))$ yields a deterministic FPTAS for~$Z_G$, also in bit time for rational activities and complex rational fields.
\end{theorem}

\begin{proof}
Fix an ordering of the endpoints of each edge and of the incident edges at each vertex. Define~$\widehat{P}_{G,e}(k)$ by substituting depth-$k$ estimates for the two magnetizations in~\eqref{eq:query}. A recursive call on~$(D,w)$ with remaining depth~$j\ge0$ proceeds as follows:
\begin{enumerate}
 \item If~$w$ is isolated in~$D$, return~$h(\lambda_w)$ at its current field (even if~$j=0$).
 \item Otherwise, if~$j=0$, return~$1$ (equivalently, spin ratio~$R=0$).
 \item Let~$f=wy$ be the first remaining edge incident to~$w$ in~$D$. Divide~$\lambda_w$ by~$q$ and delete~$f$ to form~$J$. Recursively evaluate~$a,b,c,d$ at depth~$j-1$ on
 \begin{equation*}
  (J,w)\,,\qquad (J,y)\,,\qquad (J^{[w]},y)\,,\qquad (J^{[y]},w)\,,
 \end{equation*}
 and return~$T_q\bigl(F_{t_f}(a,b,c,d)\bigr)$.
\end{enumerate}
By~\eqref{eq:scale} and~\eqref{eq:split}, running to exhaustion computes~$M_w(D)$ exactly. Whenever a vertex~$w$ is queried for the first time along a branch, at least one incident edge is already absent (either the query edge~$e$ or the edge just crossed). Since every division at~$w$ deletes another incident edge, $w$ is divided by~$q$ at most~$\Delta-1$ times along any branch, so every active field has modulus at most~$\lambda_{\max}/q^{\Delta-1}\le q<1$. At a depth-$0$ cutoff, \eqref{eq:disk} and~\eqref{eq:spin-ratio} give~$\chi(M,1)\le|h(M)|\le q$. By~\cref{lem:error}(a)--(b), each depth multiplies the~$\chi$-error by~$q$, so both root calls in~\eqref{eq:query} have~$\chi$-error at most~$q^{k+1}$. The first inequality in~\eqref{eq:cost} follows as at the end of the proof of~\cref{thm:ssm}.

To estimate~$Z_G$, insert the edges of~$G$ in order as~$G_i=G_{i-1}+e_i$ starting from the edgeless graph~$G_0$, and telescope:
\begin{equation}\label{eq:telescope}
 Z_G=\frac{\prod_{v\in V}(1+\lambda_v)}{\prod_{i=1}^m P_{G_i,e_i}}\,,\qquad
 \widehat{Z}_G(k)=\frac{\prod_{v\in V}(1+\lambda_v)}{\prod_{i=1}^m \widehat{P}_{G_i,e_i}(k)}\,.
\end{equation}
The reciprocal relative error bound and~\eqref{eq:product} yield the second inequality in~\eqref{eq:cost}. Choosing rational~$r_0\in[\lambda_{\max},(1+\lambda_{\max})/2]$ and~$q=1-(1-r_0)/\Delta$ gives~$q^\Delta\ge r_0\ge\lambda_{\max}$ by Bernoulli's inequality. For~$m>0$ and~$0<\eps<1$, taking the least~$k\ge0$ with~$q^{k+1}\le\eps/(24m)$ yields~$k=O(\Delta\log(2m/\eps)/(1-\lambda_{\max}))$ and relative error at most~$e^{\eps/2}-1\le\eps$ (since~$\log L(s)\le3s$ for~$s\le1/2$). If~$|\lambda_v|\ge1/\lambda_{\max}$ for all~$v$, reverse all spins, run the algorithm on reciprocal fields, and multiply by~$\prod_v\lambda_v$.

\emph{Complexity.} Each edge query makes~$O(4^k)$ recursive calls, scanning~$O(\Delta)$ incidences per call and undoing local edits in depth-first traversal, for~$O_\Delta(n+m4^k)$ arithmetic operations overall (if~$m=0$, return~$\prod_v(1+\lambda_v)$ directly). Representing complex rationals as~$(a+ib)/c$ with integers~$a,b,c$, $c>0$, each recursive level multiplies bit lengths by at most an absolute constant~$C$, so bit lengths at depth~$k$ grow by~$C^{k+1}=\mathrm{poly}(m/\eps)$. Hence bit complexity is polynomial in the input length and~$1/\eps$.
\end{proof}

\subsection{A Weitz-type tree}\label{sec:tree}

On graphs of maximum degree three, one can delete the queried vertex~$v$ completely instead of deleting one edge at a time. Since the incoming edge is already missing, $v$ has at most two remaining neighbors~$x,y$ in~$D$. Put~$p=t_{vx}$, $r=t_{vy}$, $J=D-v$, and~$(a,b,c,d)=(M_x(J),M_y(J),M_y(J^{[x]}),M_x(J^{[y]}))$. Expanding~$(1+ps_v s_x)(1+rs_v s_y)=1+prs_x s_y+s_v(ps_x+rs_y)$ and factoring~$C_J(x,y)=ac=bd$ in both orders puts both the edge scan and the vertex-deletion walk into one common local form:
\begin{equation}\label{eq:local}
 R=\omega\,h(Y)\,,\qquad
 Y=\frac{p}{a^{-1}+prc}+\frac{r}{b^{-1}+prd}\,,
\end{equation}
with returned magnetization~$h(R)$. For the walk, $\omega=\lambda_v$ (and~$Y=pa$ when one neighbor remains); for the edge scan, $(p,r,\omega)=(1,t_f,q)$. For~$p,r\in[0,1]$ with~$p+r>0$ the map~$Y$ is stable by the proof of~\cref{lem:stable} (and~$Y=0$ when~$p=r=0$), so the degree-three walk satisfies~\eqref{eq:cost} with~$q=\lambda_{\max}$ using only the original fields up to signs.

Weitz~\cite{Weitz06} represented hard-core vertex marginals by self-avoiding walk trees with pinned leaves. Analogues cover binary pairwise models~\cite{JungShah07,ZLB11} and complex Ising spin ratios~\cite[Proposition~26]{PetersRegts20}. Here the query is an edge and the truncations have free boundary. The recursion~\eqref{eq:local} adds two fractions, whereas an ordinary Ising tree multiplies contributions from children: at a vertex with field~$\lambda$ and child spin ratios~$z_i$ across edges of reciprocal activities~$b_i=1/\beta_i\in(0,1]$,
\begin{equation}\label{eq:ordinary}
 R=\lambda\prod_i\phi_{b_i}(z_i)\,,\qquad
 \phi_b(z)=\frac{z+b}{1+bz}\,.
\end{equation}
We realize~\eqref{eq:local} by a single finite Ising tree~$T$ of maximum degree at most three, with a marked edge~$g$ of activity~$\beta_e$. Let~$T_{\le j}$ be the induced subtree on vertices at distance at most~$j$ from the nearer endpoint of~$g$, retaining all original fields and interactions on~$T_{\le j}$ (free truncation).

\begin{theorem}[Exact Weitz-type Ising tree]\label{thm:tree}
Under the assumptions of~\cref{thm:algorithm}, fix~$e$, the scan orders, and~$q$. There exists a finite Ising tree~$T$ of maximum degree at most three with a marked edge~$g$ of activity~$\beta_e$, all edge activities finite and at least one, and all fields of modulus at most~$q_*<1$ depending only on~$\Delta,\lambda_{\max}$ (real for real input), such that
\begin{equation}\label{eq:tree}
 P_{G,e}=P_{T,g}\,,\qquad
 \widehat{P}_{G,e}(k)=P_{T_{\le 14k+2},g}\quad(k\ge0)\,.
\end{equation}
After linear preprocessing, $T_{\le j}$ can be generated in~$O_{\Delta,\lambda_{\max}}(2^j)$ arithmetic operations allowing square roots. The same statement holds for the walk~\eqref{eq:local} at maximum degree three.
\end{theorem}

We prove~\cref{thm:tree} in~\cref{sec:tree-proof}.

\paragraph{Weitz's algorithm on the tree.}
\Cref{thm:tree} gives Weitz's algorithm in its original form: build a tree of the same model, cut it at logarithmic depth, and evaluate what remains from the leaves. For each edge~$e_i$ in~\eqref{eq:telescope}, generate the tree of~$P_{G_i,e_i}$ down to depth~$14k+2$, evaluate it from the leaves to~$g$ by~\eqref{eq:ordinary}, and use the result as the estimate of~$P_{G_i,e_i}$. By~\eqref{eq:tree} this is exactly~$\widehat{P}_{G_i,e_i}(k)$. The bounds~\eqref{eq:cost} therefore hold for the tree at radius~$14k+2$. If the incidence lists are updated as each~$e_i$ is inserted, the total number of arithmetic operations, including square roots, is~$O_{\Delta,\lambda_{\max}}(n+m2^{14k})$, which is polynomial in~$n$, $m$ and~$1/\eps$. The edge scan computes the same estimates faster.

\section{Optimal mixing and perfect sampling}\label{sec:mixing}

We first prove that the single-edge heat bath mixes in optimal time, using the influence bounds of~\cref{sec:si}. The perfect sampler in~\cref{sec:perfect} then runs this chain.

Let~$\mu$ be the random-cluster law~\eqref{eq:intro-rc} on~$G=(V,E)$ with~$m\ge1$ edges. Write~$\Ent_\mu f=\mu[f\log f]-\mu[f]\log\mu[f]$ and let~$\Ent_e$ denote entropy with respect to the conditional law of edge~$e$ given all other edges. For a Markov chain with stationary law~$\mu$, let~$t_{\mathrm{mix}}(\eps)$ be the least~$t$ such that from every initial configuration the law after~$t$ steps is within total variation distance~$\eps$ of~$\mu$. We write~$\TV$ for this distance.

\begin{theorem}[Entropy factorization and optimal mixing]\label{thm:mixing}
Fix~$0<p_{\min}<1$ and~$0\le\lambda_{\max}<1$. There is a constant~$C_0=C_0(p_{\min},\lambda_{\max})$ such that on every finite simple graph~$G=(V,E)$ with~$m\ge1$ edges, $p_{\min}\le p_e<1$, and~$0\le\lambda_v\le\lambda_{\max}$, the random-cluster law~$\mu$ in~\eqref{eq:intro-rc} satisfies, for every~$f\ge0$,
\begin{equation}\label{eq:at}
 \Ent_\mu f\le C_0\sum_{e\in E}\mu[\Ent_e f]\,.
\end{equation}
Consequently, for~$0<\eps\le1/2$ the uniform random-scan single-edge heat bath for~$\mu$ satisfies~$t_{\mathrm{mix}}(\eps)=O_{p_{\min},\lambda_{\max}}(m\log(m/\eps))$, and for~$m\ge2$ and~$0<\eps\le1/4$,
\begin{equation}\label{eq:opt-mix}
 t_{\mathrm{mix}}(\eps)=\Theta_{p_{\min},\lambda_{\max}}\bigl(m\log(m/\eps)\bigr)\,.
\end{equation}
All constants are independent of the maximum degree and of~$p_{\max}=\max_e p_e$.
\end{theorem}

The proof of~\eqref{eq:at} uses the influence bounds of~\cref{sec:si} twice. For tilted random clusters they control the entropy lost as we reveal closed edges (\cref{lem:restricted}). For the posterior law of~$X$ given~$Y$ they enter as entropic independence (\cref{cor:entropic}), which controls how much a change of density can move the edge marginals (\cref{lem:posterior}). Power interpolation then gives a strong data processing inequality (\cref{lem:sdpi}), and~\eqref{eq:at} follows.

In this section~$K=1+2\rho/(1-\rho)^2$ with~$\rho=\lambda_{\max}$, the constant that stability gives in~\cref{prop:si}. Only the row sum bound enters, so the sharp constant of~\cref{thm:cov} would also do, with a smaller~$C_0$. So would the coupling of Chen and Zhang~\cite[Lemma~4.6]{CZ}. Their lemma allows all parity targets and edge weights at most one, and complementing an edge of larger weight inverts the weight and flips the targets at its two endpoints.

\subsection{Single-edge conditionals}\label{sec:conditionals}

For any edge~$e=uv$ and configuration~$y_{-e}$ on~$E\setminus\{e\}$, if~$u$ and~$v$ are already connected in~$y_{-e}$, then~$e$ opens with probability~$p_e$. Otherwise, joining their components of field products~$a,b\in[0,1]$ multiplies the component weight in~\eqref{eq:intro-rc} by~$(1+ab)/((1+a)(1+b))\in[1/2,1]$, so~$e$ opens with probability
\begin{equation}\label{eq:threshold}
 q_e(a,b)=\frac{p_e(1+ab)}{1+ab+(1-p_e)(a+b)}\,,\qquad
 -\partial_a q_e=\frac{p_e(1-p_e)(1-b^2)}{\bigl(1+ab+(1-p_e)(a+b)\bigr)^2}\in\Bigl[0,\frac14\Bigr]\,.
\end{equation}
We use three consequences.
\begin{enumerate}
 \item The conditional closed-to-open odds of~$e$ given~$y_{-e}$ lie in~$[(1-p_e)/p_e,\,2(1-p_e)/p_e]$. Hence~$\frac12 p_e\le\mu(Y_e=1\mid y_{-e})\le p_e$ and~$1-p_e\le\mu(Y_e=0\mid y_{-e})\le 2(1-p_e)$.
 \item Adding edges to~$y_{-e}$ decreases~$a,b$ until connectivity raises the opening probability to~$q_e(0,0)=p_e$. Thus the single-edge heat bath is monotone: two chains with the same edge choices and uniform thresholds~$U\in[0,1)$ preserve inclusion.
 \item The bound~$-\partial_a q_e,-\partial_b q_e\le1/4$ controls how sensitive the opening threshold is to distant vertices.
\end{enumerate}

\subsection{Revealing closed edges}\label{sec:reveal}

Write~$d(a,b)=a\log(a/b)-a+b$ for~$a,b>0$. Following the negative-field localization of Chen and Eldan~\cite{CE25} and its random-cluster application by Feng and Yang~\cite{FY}, we reveal closed edges of~$Y$ at independent unit exponential rates. For functions whose value rises by at most a bounded factor upon closing one edge, \cref{cor:rc-influence} controls the entropy loss uniformly in~$m$ and~$p_{\max}$.

\begin{lemma}[Restricted directional entropy inequality]\label{lem:restricted}
Suppose~$H>0$ on~$2^E$ satisfies~$H(y-e)\le B H(y)$ for every~$y\subseteq E$ and~$e\in y$, with~$B\ge1$. Setting~$L_B=4B(1-p_{\min})/p_{\min}$,
\begin{equation}\label{eq:dir}
 \Ent_\mu H\le(1+L_B)^{(K-1)/2}\sum_{y\subseteq E}\mu(y)\sum_{e\notin y}d\bigl(H(y),H(y+e)\bigr)\,.
\end{equation}
\end{lemma}

\begin{proof}
Let~$W=E\setminus Y$ be the set of closed edges. At time~$s\ge0$, put~$\theta=e^{-s}$ and form a revealed subset~$S\subseteq W$ by including each closed edge independently with probability~$1-\theta$. Let~$\gamma(w)=\mu(E\setminus w)$ and~$h_w=H(E\setminus w)$, and for each~$S\subseteq E$ set
\begin{equation*}
 a_S=\sum_{w\supseteq S}\gamma(w)\theta^{|w|-|S|}\,,\qquad
 b_S=\sum_{w\supseteq S}\gamma(w)h_w\theta^{|w|-|S|}\,.
\end{equation*}
Then~$\PP(S)=(1-\theta)^{|S|}a_S$, and conditional on~$S$, the remaining open-edge law~$\sigma=\mathcal{L}(Y\mid S)$ is~\eqref{eq:intro-rc} on~$E\setminus S$ with closed-to-open parameter odds~$x_e=\theta(1-p_e)/p_e$, while~$\sigma H=b_S/a_S$. Define~$A(s)=\E[\Ent_\sigma H]=\mu[H\log H]-\sum_S(1-\theta)^{|S|}b_S\log(b_S/a_S)$.

\emph{Exact entropy derivative.} Write~$\widehat{\sigma}=H\sigma/(\sigma H)$, $q_e=\sigma(W_e=1)=\theta a_{S+e}/a_S$, and~$r_e=\widehat{\sigma}(W_e=1)=\theta b_{S+e}/b_S$ for~$e\notin S$. Since~$\partial_\theta a_S=\sum_{e\notin S}a_{S+e}$ and~$\partial_\theta b_S=\sum_{e\notin S}b_{S+e}$, applying~$\partial_s=-\theta\partial_\theta$ and reindexing the terms from~$\partial_\theta(1-\theta)^{|S|}$ by removing one element from~$S$ gives
\begin{equation}\label{eq:rate-exact}
 -A'(s)=\sum_S\sum_{e\notin S}\theta(1-\theta)^{|S|}
 \left[b_{S+e}\log\frac{b_{S+e}a_S}{a_{S+e}b_S}-b_{S+e}+\frac{b_S a_{S+e}}{a_S}\right]
 =\E\Bigl[(\sigma H)\sum_{e\notin S}d(r_e,q_e)\Bigr]\,.
\end{equation}

\emph{Controlling the tilts.} Under~$\sigma$, by~\eqref{eq:threshold} the conditional closed-to-open odds of~$e\notin S$ given all other edges in~$E\setminus S$ lie in~$[x_e,2x_e]$. Hence~$q_e\ge x_e/(1+x_e)>0$. Since~$H>0$ and~$H(y-e)\le BH(y)$, the conditional closed-to-open odds under~$\widehat{\sigma}$ are positive and at most~$2Bx_e$, giving~$0<r_e\le2Bx_e/(1+2Bx_e)$ and therefore~$r_e/q_e\in(0,2B]$.

Tilt~$\sigma$ by~$\prod_{e\notin S}z_e^{W_e}$ for any~$z\in(0,2B]^{E\setminus S}$. The resulting law is again of the form~\eqref{eq:intro-rc}, with closed-to-open parameter odds~$z_e x_e$ and hence
\begin{equation*}
 1-t'_e=\frac{2z_e x_e}{1+2z_e x_e}\le\frac{L_B\theta}{1+L_B\theta}\,.
\end{equation*}
Work on the unrevealed edges~$E\setminus S$. Complementing their indicators preserves the covariance matrix. By the first inequality in~\eqref{eq:rc-tail} and the off-diagonal row bound~\eqref{eq:si-row}, every absolute row sum of~$\diag(\Var W_e)^{-1}\Cov(W)$ is at most~$\alpha(s)$ below. Diagonal similarity as in the proof of~\cref{prop:si} and~$\Var W_e\le\E W_e$ give
\begin{equation}\label{eq:total-var}
 \Cov(W)\preceq\alpha(s)\diag(\E W_e)\,,\qquad
 \alpha(s)=1+\frac{K-1}{2}\frac{L_B\theta}{1+L_B\theta}\,.
\end{equation}

\emph{Gr\"onwall and the~$\theta\downarrow0$ limit.} We use the generating-function argument for entropic independence of Anari et al.~\cite{AJK22} on a restricted set of tilts. Fix~$s\ge0$ and write~$\alpha=\alpha(s)\ge1$. On~$(0,2B]^{E\setminus S}$, the function~$\Lambda(z)=\log\sigma[\prod_{e\notin S}z_e^{W_e/\alpha}]$ is concave: multiplying its Hessian on both sides by~$\alpha\diag(z)$ yields~$\Cov(W)-\alpha\diag(\E W)$ under the tilt~$z^{1/\alpha}$, which still lies in~$(0,2B]^{E\setminus S}$ (as~$\alpha\ge1$ and~$2B\ge2$) and is negative semidefinite by~\eqref{eq:total-var}. Using the tangent inequality~$\Lambda(z)\le\alpha^{-1}\sum_{e\notin S}q_e(z_e-1)$ at~$z=\mathbf{1}$ and the Gibbs variational bound at~$z_e=r_e/q_e\in(0,2B]$ yields
\begin{equation*}
 \alpha D_{\mathrm{KL}}(\widehat{\sigma}\Vert\sigma)
 \ge\sum_{e\notin S}r_e\log z_e-\alpha\Lambda(z)
 \ge\sum_{e\notin S}d(r_e,q_e)\,.
\end{equation*}
Multiplying by~$\sigma H$, taking expectation over~$S$, and comparing with~\eqref{eq:rate-exact} gives~$-A'(s)\le\alpha(s)A(s)$. Integrating~$\alpha(s)=1-\frac{K-1}{2}\frac{d}{ds}\log(1+L_B e^{-s})$ from~$0$ to~$s$ gives
\begin{equation*}
 A(0)\le\left(\frac{1+L_B}{1+L_B e^{-s}}\right)^{(K-1)/2}e^s A(s)\,.
\end{equation*}
As~$s\to\infty$ ($\theta\downarrow0$), for each~$S\subseteq E$ the main atom~$w=S$ has~$h_S-\sigma H=O(\theta)$, contributing~$O(\theta^2)$ to~$\Ent_\sigma H=\sigma[d(H,\sigma H)]$, while single-edge atoms~$w=S+e$ ($e\notin S$) carry joint weight~$\theta\gamma(S+e)(1+O(\theta))$ and all larger~$w$ carry~$O(\theta^2)$. Hence
\begin{equation*}
 \lim_{s\to\infty}e^s A(s)=\sum_{S\subseteq E}\sum_{e\notin S}\gamma(S+e)\,d(h_{S+e},h_S)
 =\sum_{y\subseteq E}\mu(y)\sum_{e\notin y}d\bigl(H(y),H(y+e)\bigr)\,,
\end{equation*}
relabeling~$y=E\setminus(S+e)$. Since~$A(0)=\Ent_\mu H$, this proves~\eqref{eq:dir}.
\end{proof}

\subsection{Posterior comparison and reversing the conditioning}\label{sec:posterior}

For any positive function~$g$ on subgraphs~$x\subseteq E$, define its posterior average~$Tg(y)=\pi_y g=\E[g(X)\mid Y=y]$. Closing an edge~$e\in y$ simply conditions~$\pi_y$ on~$X_e=0$, which automatically supplies the ratio bound required by~\cref{lem:restricted} with an absolute constant.

\begin{lemma}[Entropy comparison for posterior averages]\label{lem:posterior}
There exists~$C=C(p_{\min},\lambda_{\max})\ge1$ such that for every~$g>0$ and every~$1\le a\le3$,
\begin{equation}\label{eq:posterior}
 \Ent_\mu\bigl[(Tg)^a\bigr]\le C\,\mu\!\left[(Tg)^a\frac{\Ent_{\pi_Y}g}{Tg}\right].
\end{equation}
\end{lemma}

\begin{proof}
Fix~$y\subseteq E$ and write~$\pi=\pi_y$, $\widehat{\pi}=g\pi/(\pi g)$. For~$e\in y$, let~$v_e=\pi(X_e=0)$ and~$w_e=\widehat{\pi}(X_e=0)$. By the joint weight~\eqref{eq:joint}, summing over~$x\subseteq y-e$ gives~$\PP(Y=y,X_e=0)=(t_e/(1-t_e))\PP(Y=y-e)$ and
\begin{equation*}
 v_e=\frac{t_e}{1-t_e}\,\frac{\mu(y-e)}{\mu(y)}=\frac{p_e}{2(1-p_e)}\,\frac{\mu(y-e)}{\mu(y)}\,,\qquad
 \frac{Tg(y-e)}{Tg(y)}=\frac{w_e}{v_e}\,.
\end{equation*}
Since~$\mu(y-e)/\mu(y)\in[(1-p_e)/p_e,\,2(1-p_e)/p_e]$ by~\eqref{eq:threshold}, we obtain~$v_e\in[1/2,1]$ and~$Tg(y-e)/Tg(y)\le2$ unconditionally.

Apply~\cref{lem:restricted} to~$H=(Tg)^a$ ($1\le a\le3$) with~$B=2^3=8$. Using~$\mu(y-e)/\mu(y)\le2/p_{\min}$, $d(z,1)\le(z-1)^2$ for~$z>0$, and the derivative bound~$|(w_e/v_e)^a-1|\le3\cdot2^2\cdot|w_e/v_e-1|\le24|w_e-v_e|$ on~$[0,2]$, each summand in~\eqref{eq:dir} with open endpoint~$y$ (relabeling~$y\leftarrow y+e$) satisfies
\begin{equation*}
 \mu(y-e)\,d\bigl(H(y-e),H(y)\bigr)
 \le\frac{2}{p_{\min}}\mu(y)H(y)\bigl((w_e/v_e)^a-1\bigr)^2
 \le\frac{1152}{p_{\min}}\mu(y)H(y)(w_e-v_e)^2\,.
\end{equation*}
The posterior~$\pi=\pi_y$ is the parity law on~$(V,y)$ with unit weights. By the remark after~\cref{cor:entropic}, \eqref{eq:entropic} holds with the present~$K$. With Pinsker's inequality on each edge this gives
\begin{equation*}
 \frac{\Ent_\pi g}{\pi g}
 \ge\frac1K\sum_{e\in y}\frac{\Ent_\pi\bigl(\pi[g\mid X_e]\bigr)}{\pi g}
 \ge\frac{2}{K}\|w-v\|_2^2\,.
\end{equation*}
Summing over~$y\subseteq E$ proves~\eqref{eq:posterior} with~$C=(576K/p_{\min})(1+32(1-p_{\min})/p_{\min})^{(K-1)/2}$.
\end{proof}

\begin{lemma}[Strong data processing for the hidden subgraph]\label{lem:sdpi}
With~$C=C(p_{\min},\lambda_{\max})$ from~\cref{lem:posterior} and~$R=1+1/(2C)>1$, every~$f\ge0$ on~$2^E$ satisfies
\begin{equation}\label{eq:sdpi}
 \Ent_{\nu_t}\bigl(\E[f(Y)\mid X]\bigr)\le R^{-1}\Ent_\mu f\,.
\end{equation}
\end{lemma}

\begin{proof}
For~$g>0$ and~$1/2\le s\le1$, put~$r(s)=1+(1-s)/C$, $M_s=T(g^s)$, and~$H_s=M_s^{r/s}$. Then~$1\le r/s\le3$, $r'=-1/C$, and~$s\le r$. Differentiating~$r^{-1}\log\mu H_s$ using~$sM'_s-M_s\log M_s=\Ent_{\pi_Y}(g^s)$ gives
\begin{align*}
 \frac{d}{ds}\left(\frac{\log\mu H_s}{r}\right)
 &=-\frac{\Ent_\mu H_s}{Cr^2\,\mu H_s}+\frac{1}{s^2\,\mu H_s}\mu\!\left[H_s\frac{\Ent_{\pi_Y}(g^s)}{M_s}\right]\\
 &\ge\frac{s^{-2}-r^{-2}}{C}\,\frac{\Ent_\mu H_s}{\mu H_s}\ge0\,,
\end{align*}
where the first inequality applies~\cref{lem:posterior} to~$g^s$ with exponent~$a=r/s\in[1,3]$. Comparing~$s=1/2$ (where~$r=R$) and~$s=1$ (where~$r=1$) with~$g=e^\varphi$ and applying Jensen's inequality~$e^{\frac12 T\varphi}\le T(e^{\varphi/2})$ gives
\begin{equation*}
 \mu\bigl[e^{R\,T\varphi}\bigr]\le\mu\bigl[(Te^{\varphi/2})^{2R}\bigr]\le\bigl(\mu[Te^\varphi]\bigr)^R=\bigl(\nu_t[e^\varphi]\bigr)^R\,.
\end{equation*}
Now normalize~$\mu f=1$ (with~$f>0$ first; general~$f\ge0$ follows by continuity) and put~$f_X(x)=\E[f(Y)\mid X=x]$. Since~$\nu_t[f_X\varphi]=\mu[f\,T\varphi]$, every~$\varphi:2^E\to\mathbb{R}$ satisfies
\begin{equation*}
 R\bigl(\nu_t[f_X\varphi]-\log\nu_t[e^\varphi]\bigr)
 \le\mu[f\,R\,T\varphi]-\log\mu\bigl[e^{R\,T\varphi}\bigr]\le\Ent_\mu f\,.
\end{equation*}
Taking the supremum over~$\varphi$ yields~$R\Ent_{\nu_t}f_X\le\Ent_\mu f$.
\end{proof}

\subsection{Completing the proof of optimal mixing}\label{sec:opt-proof}

\begin{proof}[Proof of \cref{thm:mixing}]
\emph{Step 1. Approximate tensorization of entropy.}
By the entropy chain rule and~\cref{lem:sdpi}, every~$f\ge0$ satisfies
\begin{equation*}
 (1-R^{-1})\Ent_\mu f
 \le\E\bigl[\Ent(f(Y)\mid X)\bigr]
 \le\sum_{e\in E}\E\bigl[\Ent(f(Y)\mid X,Y_{-e})\bigr]
 \le\sum_{e\in E}\mu[\Ent_e f]\,.
\end{equation*}
The middle inequality is tensorization for the conditionally independent law of~$Y$ given~$X$, and the last follows from the entropy chain rule upon dropping the extra conditioning on~$X$. This proves~\eqref{eq:at} with~$C_0=R/(R-1)=1+2C$.

\emph{Step 2. Upper bound from an arbitrary start.}
The warm start below follows the last-update argument of Anari et al.~\cite{ALO21}. By~\eqref{eq:threshold}, every conditional probability of either edge state varies by a factor of at most two, even after pinning.
Each single-edge heat-bath update replaces a density by its conditional expectation given~$Y_{-e}$. By~\eqref{eq:at}, the entropy chain rule, and convexity of entropy, averaging one random update over~$e\in E$ contracts relative entropy by a factor at most~$1-1/(mC_0)$.

Since~$p_e$ may approach~$1$, the initial relative entropy can be arbitrarily large. For a warm start, run~$t_1=\lceil m\log(2m/\eps)\rceil$ updates. By a union bound, the probability that some edge is never chosen is at most~$m(1-1/m)^{t_1}\le\eps/2$. Condition on any fixed update order covering all~$m$ edges, and let~$P$ be the product law on~$2^E$ with open probabilities~$p_e$. By~\eqref{eq:threshold}, every one-edge conditional open probability is at most~$p_e$ and every conditional closed probability is at most~$2(1-p_e)$. Following the last update of each edge in chronological order gives final probability at most~$2^{m-|y|}P(y)$ at every~$y\subseteq E$. Conversely, exposing edges successively and averaging the lower bounds~$\mu(Y_e=1\mid y_{-e})\ge\frac12 p_e$ and~$\mu(Y_e=0\mid y_{-e})\ge 1-p_e$ gives~$\mu(y)\ge2^{-|y|}P(y)$. Hence, conditional on covering~$E$, the density relative to~$\mu$ is at most~$2^m$ and the relative entropy is at most~$m\log2$.

Running~$t_2=\lceil mC_0\log(2m\log(2)/\eps^2)\rceil$ further independent updates contracts this relative entropy to at most~$\eps^2/2$. By Pinsker's inequality, the total variation distance conditional on covering is at most~$\eps/2$; adding the~$\eps/2$ failure probability gives~$t_{\mathrm{mix}}(\eps)\le t_1+t_2=O_{p_{\min},\lambda_{\max}}(m\log(m/\eps))$.

\emph{Step 3. Matching instance-wise lower bound.}
Assume~$m\ge2$ and~$0<\eps\le1/4$. We use the monotone coupling of~\cref{sec:conditionals}.

First, couple the chains~$L_t$ from~$\varnothing$ and~$H_t$ from~$E$. An edge~$e_0$ is untouched during the first~$t$ steps with probability~$(1-1/m)^t$, and then~$L_t(e_0)=0$ and~$H_t(e_0)=1$. Since always~$L_t(e_0)\le H_t(e_0)$,
\begin{equation*}
 \max\bigl\{\TV(\mathcal{L}(L_t),\mu),\,\TV(\mathcal{L}(H_t),\mu)\bigr\}
 \ge\tfrac12\TV(\mathcal{L}(L_t),\mathcal{L}(H_t))
 \ge\tfrac12(1-1/m)^t\,.
\end{equation*}
Since~$m\ge2$ implies~$(1-1/m)^m\ge1/4$, this exceeds~$\eps$ whenever~$t<\frac{m}{2\log2}\log\frac{1}{2\eps}$, giving~$t_{\mathrm{mix}}(\eps)=\Omega(m\log(1/\eps))$ for all~$m\ge2$ and~$0<\eps\le1/4$.

For the~$\Omega(m\log m)$ bound, we adapt the coupon collector argument for Ising spins from the appendix of Ding and Peres~\cite{DP11}. Couple~$L_t$ with a stationary chain~$Y_t\sim\mu$, so~$L_t\subseteq Y_t$ at every step. Let~$U_t\subseteq E$ be the set of edges not updated in the first~$t$ steps; then~$L_t\cap U_t=\varnothing$, whence~$|Y_t|-|L_t|\ge|Y_t\cap U_t|$. Conditional on the edge choices, which determine~$U_t$, every step preserves~$\mu$, so~$Y_t$ still has law~$\mu$. Each edge is open with probability at least~$t_e\ge c:=p_{\min}/(2-p_{\min})$ by the hidden-subgraph representation, and~\eqref{eq:total-var} at~$s=0$, $S=\varnothing$ and~$z=\mathbf{1}$, where~$\alpha(0)\le K$, bounds the variance, so for any fixed~$U\subseteq E$
\begin{equation*}
 \E_\mu|Y\cap U|\ge c|U|\,,\qquad
 \Var_\mu(|Y\cap U|)\le K|U|\,.
\end{equation*}
Take~$m\ge4$ and~$t=\lfloor\frac14 m\log m\rfloor$. Since~$1-1/m\ge e^{-4/(3m)}$ for~$m\ge4$, the mean~$M=\E|U_t|=m(1-1/m)^t$ satisfies~$M\ge m^{2/3}$. The indicators~$\one\{e\in U_t\}$ are pairwise negatively correlated, so~$\Var|U_t|\le M$. By Chebyshev's inequality, each of
\begin{equation*}
 |U_t|\ge\tfrac12M\,,\qquad
 |Y_t\cap U_t|\ge\tfrac14cM\,,\qquad
 \bigl||Y_t|-\E_\mu|Y|\bigr|<\tfrac18cM
\end{equation*}
fails with probability~$O_{c,K}(m^{-1/3})$, the second conditionally on~$U_t$ satisfying the first. The last bound uses~$\Var_\mu|Y|\le Km$ and~$M^2\ge m^{4/3}$. Set~$A=\{y\subseteq E:|y|\le\E_\mu|Y|-cM/8\}$. On all three events~$|L_t|\le|Y_t|-|Y_t\cap U_t|\le\E_\mu|Y|-cM/8$, so~$L_t\in A$, while~$Y_t\notin A$. Hence
\begin{equation*}
 \TV(\mathcal{L}(L_t),\mu)\ge\PP(L_t\in A)-\mu(A)\ge1-O_{c,K}(m^{-1/3})\,,
\end{equation*}
which exceeds~$1/4$ for all~$m\ge m_0(p_{\min},\lambda_{\max})$. Thus~$t_{\mathrm{mix}}(\eps)\ge t_{\mathrm{mix}}(1/4)\ge\lfloor\frac14 m\log m\rfloor$ for~$m\ge m_0(p_{\min},\lambda_{\max})$. For~$2\le m<m_0(p_{\min},\lambda_{\max})$, the first lower bound~$\Omega(m\log(1/\eps))$ already matches~$\Omega_{p_{\min},\lambda_{\max}}(m\log(m/\eps))$ since~$\eps\le1/4$. Combining both lower bounds with Step~2 establishes~\eqref{eq:opt-mix}.
\end{proof}

\subsection{Swendsen--Wang dynamics}\label{sec:sw}

One step of the Swendsen--Wang dynamics~\cite{SwendsenWang87} with external fields~\cite{FGW} takes an Ising configuration, opens each edge~$e$ with equal endpoint spins independently with probability~$p_e$, and closes all other edges. It then gives every connected component~$A$ of open edges a fresh common spin, equal to~$-1$ with probability~$\lambda_A/(1+\lambda_A)$ for~$\lambda_A=\prod_{v\in A}\lambda_v$. Feng, Guo and Wang~\cite{FGW} compared this chain with the single-edge heat bath in relative entropy. Their comparison does not involve the degree, so~\eqref{eq:at} applies.

\begin{corollary}[Swendsen--Wang at arbitrary degree]\label{cor:sw}
In the setting of~\cref{thm:mixing}, let~$\beta_e=(1-p_e)^{-1}$ and~$\beta_{\max}=\max_e\beta_e$. For~$0<\eps\le1/2$ the Swendsen--Wang dynamics for the Ising model~\eqref{eq:intro-model} satisfies
\begin{equation}\label{eq:sw}
 t_{\mathrm{mix}}^{\mathrm{SW}}(\eps)=O_{p_{\min},\lambda_{\max}}\left(m\log\frac{m\log(2\beta_{\max})}{\eps}\right).
\end{equation}
\end{corollary}

\begin{proof}
Consider the chain on open edge sets that colors the components and then redraws the edges. It preserves~$\mu$. By~\eqref{eq:at} and the entropy chain rule, forgetting the state of a uniformly random edge contracts the entropy relative to~$\mu$ by a factor at most~$1-1/(mC_0)$. By~\cite[Lemma~7.2]{FGW}, one step of the chain then contracts it by a factor at most~$1-1/(4mC_0)$. The lemma assumes~$\lambda_v>0$, and the case~$\lambda_v=0$ follows by continuity because~$C_0$ is uniform over the fields.

Start from any spin configuration and draw the first open edge set~$y$. In the ratio of its probability to~$\mu(y)$ the factors of the open edges cancel, each closed edge contributes at most~$\beta_{\max}$, and the factors of isolated vertices of~$G$ cancel with those in the normalizer of~\eqref{eq:intro-rc}. At most~$2m$ vertices remain, so the other component factors contribute at most~$2^{2m}$. The initial relative entropy is therefore at most~$m\log(4\beta_{\max})$. After~$O(mC_0\log(m\log(4\beta_{\max})/\eps))$ further steps it is at most~$2\eps^2$. The final coloring maps~$\mu$ to the Ising law and does not increase relative entropy, and Pinsker's inequality gives~\eqref{eq:sw}.
\end{proof}

At arbitrary degree and for activities in a fixed interval~$[\beta_{\min},\beta_{\max}]\subset(1,\infty)$, Feng, Guo and Wang~\cite[Theorem~1.1]{FGW} proved~$O(N^4m^2(m+\log(1/\eps)))$ with~$N=\min\{n,(1-\lambda_{\max})^{-1}\}$, also for fields equal to one. At bounded degree, their comparison in relative entropy gave~$O(n\log(n/\eps))$~\cite[Theorem~1.2]{FGW}. For uniform~$\beta$ and~$\lambda<1$ at bounded degree~$\Delta$, Chen, Ju, Miao, Yin and Zhang~\cite[Theorem~1.9]{CJMYZ26} proved the optimal order~$O_{\beta,\lambda,\Delta}(\log n)$. Whether this order holds at arbitrary degree is open.

\subsection{Perfect sampling}\label{sec:perfect}

Propp and Wilson~\cite[Section~4.2]{PW96} applied coupling from the past to Sweeny's single-edge random-cluster dynamics~\cite{Sweeny83}, and Feng, Guo and Wang~\cite[Theorem~1.3 and Section~8]{FGW} used the weighted chain for perfect Ising sampling with consistent fields. Chen and Zhang~\cite{CZ} obtained near-linear approximate sampling at arbitrary degree using dynamic connectivity. We combine~\cref{thm:mixing} with local updates of constant expected cost and Wilson's read-once construction~\cite[Section~3]{Wilson}.

\begin{theorem}[Perfect Ising sampling at arbitrary degree]\label{thm:sampler}
Let~$G=(V,E)$ be a finite simple graph with~$n$ vertices and~$m\ge1$ edges, activities~$\beta_e=(1-p_e)^{-1}$ with~$0<p_e<1$, and real fields~$0\le\lambda_v\le\lambda_{\max}<1$. Write~$t_{\mathrm{mix}}$ for the worst-start total variation mixing time of the uniform random-scan single-edge heat bath on~$\mu$ in~\eqref{eq:intro-rc}. There is a perfect Ising sampler using~$O(n+m)$ space and expected time~$O_{\lambda_{\max}}\bigl(n+m+t_{\mathrm{mix}}(1/(8m))\bigr)$ on a randomized word RAM for rational inputs of~$O(1)$ words each. In particular, when~$p_e\ge p_{\min}>0$, \cref{thm:mixing} gives expected time
\begin{equation*}
 O_{p_{\min},\lambda_{\max}}(n+m\log m)\,,
\end{equation*}
uniformly in the maximum degree and in~$p_{\max}$, with no mixing-time constant required as input.
\end{theorem}

\subsection{Deciding one update locally}\label{sec:local-update}

El{\c c}i and Weigel~\cite{EW13} used two-ended searches and threshold comparisons for the zero-field chain. Here partial field products narrow the interval of possible thresholds. To update an edge~$e=uv$ in a current open edge set~$y$, temporarily remove~$e$. By~\eqref{eq:threshold}, the opening threshold is~$p_e$ if~$u$ and~$v$ remain connected, and~$q_e(a,b)$ otherwise, where~$a,b$ are the field products of their components.

At stage~$k=1,2,\ldots$, search along open edges from~$u$ and~$v$ separately, stopping each side once it discovers~$k$ distinct vertices or exhausts its component. If the two searches meet, the threshold is~$p_e$. Otherwise an exhausted side yields its exact product and rules out connectivity, while an unfinished side has product in~$[0,a_k]$, where~$a_k\le\lambda_{\max}^k$ is the product over its~$k$ discovered vertices. Evaluating~$q_e$ at the two coordinatewise extrema encloses the threshold in an interval of width at most~$\lambda_{\max}^k/2$. If neither side finishes, the upper endpoint~$q_e(0,0)=p_e$ also covers possible connectivity.

Compare this interval with the dyadic interval of width~$2^{-k}$ given by the first~$k$ binary digits of the uniform threshold~$U$. If they are disjoint, return open or closed accordingly. Otherwise advance to stage~$k+1$ with the same random bits. For a fixed state and edge the two intervals meet with probability at most~$\lambda_{\max}^k/2+2^{1-k}$. For a constant number of coupled states sharing the random bits, a union bound gives the same tail up to a constant factor.

Store only open incidences, in doubly linked adjacency lists with a handle per edge. Until a side has discovered~$k$ vertices, every examined incidence either connects two discovered vertices or discovers a new one. Since~$G$ is simple, the scan takes~$O(k^2)$ incidences per side regardless of the maximum degree, and only touched markers are reset. On a word RAM with word size~$\Theta(\log(2+n+m))$ and independent random words, the rational products and thresholds occupy~$O(k)$ words and exact cross-multiplication takes~$\mathrm{poly}(k)$ time. Summing over~$k$ yields~$O_{\lambda_{\max}}(1)$ expected work per update. At~$k=n+1$ every threshold is exact, and an unresolved comparison continues by binary long division against fresh shared bits in~$O(n)$ space with a geometric tail. Uniform edge selection uses rejection from a power of two.

\subsection{From coalescence to spins}\label{sec:coalescence}

\begin{proof}[Proof of \cref{thm:sampler}]
Let~$L_t$ and~$H_t$ be the monotonically coupled chains started from~$\varnothing$ and~$E$, and let~$\tau$ be the first time they agree. At~$T_0=t_{\mathrm{mix}}(1/(8m))$, monotonicity gives~$\one\{\tau>T_0\}\le|H_{T_0}|-|L_{T_0}|$. Each expected open-edge count lies within~$m\cdot 1/(8m)=1/8$ of~$\E_\mu|Y|$, so~$\PP(\tau>T_0)\le\E[|H_{T_0}|-|L_{T_0}|]\le1/4$. By monotonicity and the Markov property, $\PP(\tau>rT_0)\le4^{-r}$ for every integer~$r\ge0$, whence~$\E\tau=\sum_{t\ge0}\PP(\tau>t)\le T_0\sum_{r\ge0}4^{-r}=4T_0/3$.

\emph{Read-once sampling.}
In each block, run two independent pairs of extremal chains and stop at the coalescence time~$\tau_2$ of the second pair. The first pair's update sequence defines a random map~$\Phi$ whose length~$\tau_2$ is independent of its updates, so its transition kernel preserves~$\mu$. Declare the block successful if the first pair has also coalesced ($\tau_1\le\tau_2$); by symmetry of the i.i.d.\ coalescence times~$(\tau_1,\tau_2)$, the success probability~$\alpha=\PP(\tau_1\le\tau_2)$ satisfies~$\alpha\ge1/2$, and on success~$\Phi$ is constant. Generate fresh blocks until the first success and record its common output. Then apply subsequent blocks to this state until the next success, and output the state \emph{entering} that successful block (tracking the input's image alongside the first pair and retaining a copy of the input during each block).

Let~$\zeta$ be the law of the common output given success, and let~$Q$ be the transition kernel of~$\Phi$ conditional on failure. Stationarity gives~$\mu=\alpha\zeta+(1-\alpha)\mu Q$; iterating yields~$\mu=\sum_{j\ge0}\alpha(1-\alpha)^j\zeta Q^j$, which is precisely the algorithm's output distribution (for~$\alpha=1$, the first output already has law~$\mu$). The expected number of blocks is~$2/\alpha\le4$. Whether a block reaches a given step is determined before that step's randomness is drawn, and the expected update cost is~$O_{\lambda_{\max}}(1)$ uniformly over states and edges, so Wald's identity bounds the expected work per block by~$O_{\lambda_{\max}}(m+\E\tau)=O_{\lambda_{\max}}(m+T_0)$.

\emph{Coloring clusters into Ising spins.}
We use the Edwards--Sokal coupling~\cite{ES88} underlying the Swendsen--Wang algorithm~\cite{SwendsenWang87}, with the external-field coloring rule of~\cite{CV16,FGW}. Given~$Y\sim\mu$, independently assign each connected component~$A\in\mathcal{C}(V,Y)$ spin~$-1$ with probability~$\lambda_A/(1+\lambda_A)$ and~$+1$ otherwise, where~$\lambda_A=\prod_{v\in A}\lambda_v$. Summing over edge sets~$Y$ consistent with a spin configuration~$s\in\{\pm1\}^V$ yields weight proportional to~\eqref{eq:intro-model}. To avoid multiplying long products, propose~$\pm1$ uniformly, accept~$+1$ immediately, and accept~$-1$ if independent coins of biases~$\lambda_v$ all succeed across~$v\in A$ (stopping at the first failure); repeat until accepted. Each trial succeeds with probability~$(1+\lambda_A)/2\ge1/2$, so the expected number of trials is at most~$2$ and the coloring step takes~$O(n+m)$ expected time (including isolated vertices). Combining read-once sampling and coloring proves the theorem; for~$p_e\ge p_{\min}>0$, \cref{thm:mixing} gives~$T_0=O_{p_{\min},\lambda_{\max}}(m+m\log m)$, so the expected time is~$O_{p_{\min},\lambda_{\max}}(n+m\log m)$.
\end{proof}

Jerrum and Sinclair~\cite{JS93} gave a polynomial-time FPRAS for the ferromagnetic Ising model on arbitrary graphs with consistent fields and no lower bound on~$p_e$. Under~$p_e\ge p_{\min}>0$, \cref{thm:sampler} yields a direct degree-free FPRAS by zeroing one field at a time.

\begin{corollary}[Degree-free FPRAS]\label{cor:fpras}
Under the hypotheses of~\cref{thm:sampler}, but allowing~$m=0$, and with~$0<p_{\min}\le p_e<1$, for every~$0<\eps<1$ there is a randomized algorithm returning~$\widehat{Z}$ such that~$|\widehat{Z}/Z_G(\vlambda)-1|\le\eps$ with probability at least~$3/4$, in expected time~$O_{p_{\min},\lambda_{\max}}\bigl(n^2(n+m\log m)/\eps^2\bigr)$ (or~$O(n)$ when~$m=0$), uniformly in the maximum degree and in~$p_{\max}$.
\end{corollary}

\begin{proof}
If~$m=0$, return~$\prod_{v\in V}(1+\lambda_v)$ directly. Otherwise order~$V=\{v_1,\ldots,v_n\}$ and, for~$0\le i\le n$, let~$G_i$ be the instance on~$G$ obtained by setting~$\lambda_{v_j}=0$ for all~$j>i$, leaving all edges and~$p_e\ge p_{\min}$ unchanged. In~\eqref{eq:intro-model}, $Z_{G_0}=\prod_{e\in E}\beta_e$, while for~$1\le i\le n$ setting~$\lambda_{v_i}$ to~$0$ retains the terms with~$s_{v_i}=+1$, so by~\eqref{eq:message} and~\eqref{eq:spin-ratio}
\begin{equation*}
 q_i:=\PP_{G_i}(s_{v_i}=+1)=\frac{Z_{G_{i-1}}}{Z_{G_i}}=\frac{1+M_{v_i}(G_i)}{2}=\frac{1}{1+R_{v_i}(G_i)}\in\left[\frac{1}{1+\lambda_{\max}},\,1\right]\,.
\end{equation*}
Telescoping gives~$Z_G(\vlambda)=(\prod_{e\in E}\beta_e)\prod_{i=1}^n q_i^{-1}$. For each~$i=1,\ldots,n$, draw~$N=\lceil32n/\eps^2\rceil$ independent exact Ising samples from~$G_i$ using~\cref{thm:sampler} and let~$\widehat{q}_i$ be the empirical fraction with~$s_{v_i}=+1$. Then~$\E[\widehat{q}_i/q_i]=1$ and~$\Var(\widehat{q}_i/q_i)=(1-q_i)/(Nq_i)=R_{v_i}(G_i)/N\le1/N$. By independence across~$i$,
\begin{equation*}
 \Var\!\left(\prod_{i=1}^n\frac{\widehat{q}_i}{q_i}\right)
 =\prod_{i=1}^n\left(1+\Var\frac{\widehat{q}_i}{q_i}\right)-1
 \le\left(1+\frac{1}{N}\right)^n-1
 \le\frac{2n}{N}\le\frac{\eps^2}{16}\,,
\end{equation*}
since~$N\ge2n$. By Chebyshev's inequality, the event~$|\prod_{i=1}^n(\widehat{q}_i/q_i)-1|\le\eps/2$ holds with probability at least~$3/4$. On this event every~$\widehat{q}_i$ is positive (as~$1-\eps/2>1/2$), and setting~$\widehat{Z}=(\prod_{e\in E}\beta_e)\prod_{i=1}^n\widehat{q}_i^{-1}$ (outputting~$0$ if any~$\widehat{q}_i=0$) gives~$|\widehat{Z}/Z_G(\vlambda)-1|\le(\eps/2)/(1-\eps/2)\le\eps$. Each of the~$nN$ calls to~\cref{thm:sampler} takes~$O_{p_{\min},\lambda_{\max}}(n+m\log m)$ expected time, yielding the stated bound.
\end{proof}

\section*{AI disclosure}

This paper was inspired by the first author's study of the critical Ising model~\cite{Shi26}. The AI models Astra~6.3, Claude Opus~5.6 and Gemini Neon~4 were used in its preparation.

\appendix

\section{Construction of the Weitz-type tree}\label{sec:tree-proof}

We prove~\cref{thm:tree}. \Cref{sec:tree-idea} explains where the parts of the tree come from, \cref{sec:tree-parts,sec:tree-call} assemble it, and~\cref{sec:tree-proofs} contains the proofs.

\paragraph{Calls.}
A call of the edge scan in~\cref{thm:algorithm} returns the spin ratio~$R=h(M)$ of the message~$M$ it computes. A \emph{leaf call}, at an isolated vertex, returns its current field. Every other call has four child calls with ratios~$R_1,\dots,R_4$, puts~$(a,b,c,d)=(h(R_1),\dots,h(R_4))$, and returns~$R$ by~\eqref{eq:local} with~$(p,r,\omega)=(1,t_f,q)$. A non-leaf call at remaining depth zero returns~$R=0$. All ratios satisfy~$|R|\le q$: leaf fields by the proof of~\cref{thm:algorithm}, and~$|\omega h(Y)|\le q$ because~$\Rea Y\ge0$ by~\cref{lem:stable}. For the walk, $\omega=\lambda_v$, $q=\lambda_{\max}$, and~$r=0$ when one neighbor remains. The construction below uses only~\eqref{eq:local} with~$p,r\in[0,1]$, $|\omega|\le q$ and~$|R|\le q$, so it covers both.

\paragraph{Joining the two halves.}
Deleting~$g$ splits~$T$ into two rooted trees. If their roots have ratios~$x$ and~$y$, then~\eqref{eq:insert} gives~$P_{T,g}=(1-t_e)/(1+t_e h(x)h(y))$, since negating a field in one half does not affect the other. If~$x$ and~$y$ are the values of the two root calls in~\eqref{eq:query}, exact or cut at depth~$k$, this is~$P_{G,e}$ or~$\widehat{P}_{G,e}(k)$. It therefore suffices to build, for each call, a rooted tree whose root ratio is the value of the call, both exactly and after a cut at radius~$14k+2$ and depth~$k$.

\subsection{The idea}\label{sec:tree-idea}

An Ising tree computes by a formula. By~\eqref{eq:ordinary}, every formula built from numbers, maps~$\phi_b$ with~$b\in(0,1)$ and products is a tree: each~$\phi_b$ is an edge, each factor of a product is a branch, and the nesting depth is the depth of the tree (\cref{fig:parts}). A variable~$X$, written~$\lambda X$, is a \emph{port}, a leaf with field~$\lambda$ at which another tree with root ratio~$X$ is attached by identifying the two roots and multiplying their fields. To build a tree for the recursion, we therefore have to write~\eqref{eq:local} in this form.

In the variable~$M=h(R)$, an edge multiplies~$M$ by~$h(b)=(\beta-1)/(\beta+1)$, and a field~$-1$ replaces~$M$ by~$1/M$. These are two of the three operations in~\eqref{eq:local}. The third one, addition, is missing: two branches meeting at a vertex give~$(M+M')/(1+MM')$ instead of~$M+M'$. \Cref{lem:add} supplies it. One copy of each summand cannot work, since the two contributions would multiply where they meet, and a nonconstant fractional linear~$H$ would satisfy~$H(U+V)=A(U)B(V)$, which forces~$H'/H$ to be constant. With two copies, the sum becomes a product of two edges, each above a vertex where a function of~$U$ meets a function of~$V$. Between the additions only fractional linear maps of the disk into itself remain, and~\cref{lem:path} realizes each of them as a path of three edges with all fields strictly inside the disk.

The last ingredient is the cut. A free cut just below a vertex replaces the product over its children by the empty product~$1$, while the recursion prescribes~$R=0$. \Cref{lem:head} places a small tree, the head, on top of every call, and the head returns~$0$ when it is cut below its second level. Since values after a cut are not exact, every part must accept arbitrary inputs in the closed disk. This is why a call returns~$R/\theta$, and why a small shift appears in~\cref{sec:tree-call}. A call is then a head, a path and two levels of additions, of depths~$3$, $3$, $4$ and~$4$. So child calls sit at depth~$14$, and a cut at radius~$14k+2$ meets the calls of depth~$k$ exactly at the second level of their heads. This is the second identity in~\eqref{eq:tree}.

\subsection{The parts}\label{sec:tree-parts}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[treefig,x=1cm,y=1cm,font=\small]
  \node[dep,anchor=base] at (-1.5,.62) {depth};
  \foreach \d in {0,...,4}{\node[dep] at (-1.5,-1.2*\d) {$\d$};}
  \node[head] at (0,.62) {\textbf{Path}};
  \node[vtx,label={[fld]left:$\lambda_0$}] (a0) at (0,0) {};
  \node[vtx,label={[fld]left:$\lambda_1$}] (a1) at (0,-1.2) {};
  \node[vtx,label={[fld]left:$\lambda_2$}] (a2) at (0,-2.4) {};
  \node[port] (a3) at (0,-3.6) {};\node[inp] at (a3.south) {$X$};
  \draw[bond] (a0) -- node[act,right] {$b_1$} (a1) -- node[act,right] {$b_2$} (a2) -- node[act,right] {$b_3$} (a3);
  \node[ratio,anchor=west] at (.25,0) {$F(X)$};
  \node[ratio,anchor=west] at (.25,-3.6) {$\lambda_3X$};
  \begin{scope}[xshift=6.4cm]
  \node[head] at (0,.62) {\textbf{Addition}};
  \node[vtx] (r) at (0,0) {};
  \node[fld,anchor=east,inner sep=0pt] at (-.2,.24) {$1$};
  \node[ratio,anchor=west] at (.2,.24) {$h\bigl(s(U+V)\bigr)$};
  \node[vtx] (m1) at (-2.2,-1.2) {};
  \node[vtx] (m2) at (2.2,-1.2) {};
  \draw[bond] (r) -- node[act,above left=-1pt] {$b_*$} (m1);
  \draw[bond] (r) -- node[act,above right=-1pt] {$b_*$} (m2);
  \node[ratio,anchor=east] at (-2.45,-1.2) {$f_1(U)\,g_1(V)$};
  \node[ratio,anchor=west] at (2.45,-1.2) {$f_2(U)\,g_2(V)$};
  \foreach \m/\x/\lab/\pl/\inp in {m1/-3.1/f_1\circ f/left/X,m1/-1.3/g_1\circ g/right/X',m2/1.3/f_2\circ f/left/X,m2/3.1/g_2\circ g/right/X'}{
    \node[vtx] (p1) at (\x,-2.4) {};
    \node[vtx] (p2) at (\x,-3.6) {};
    \node[port] (pp) at (\x,-4.8) {};\node[inp] at (pp.south) {$\inp$};
    \draw[bond] (\m) -- (p1) -- (p2) -- (pp);
    \node[map,\pl] at (\x,-3) {$\lab$};}
  \end{scope}
\end{tikzpicture}
\caption{Two parts read off as trees. Filled dots are vertices, open dots are ports, and the tree of the input written below a port is attached there. Left, the path~\eqref{eq:path}: each map~$\phi_{b_i}$ is an edge with parameter~$b_i$, and~$X$ enters at the port, whose field is~$\lambda_3$. Right, the addition~\eqref{eq:add} with~$U=f(X)$ and~$V=g(X')$: below each edge~$b_*$ a path for a function of~$U$ meets a path for a function of~$V$, so each input has two ports. The fields and edge parameters of these paths come from~\cref{lem:path} and are not shown. Values in red are ratios.}\label{fig:parts}
\end{figure}

\begin{lemma}[Paths of three edges]\label{lem:path}
Let~$\mathcal{F}$ be a compact family of fractional linear maps, possibly constant, with no poles on a common neighborhood of~$\overline{\D}$, each mapping~$\overline{\D}$ into~$\D$. There is~$q_0<1$ such that every nonconstant~$F\in\mathcal{F}$ has the form
\begin{equation}\label{eq:path}
 F(X)=\lambda_0\,\phi_{b_1}\Bigl(\lambda_1\,\phi_{b_2}\bigl(\lambda_2\,\phi_{b_3}(\lambda_3X)\bigr)\Bigr)\,,\qquad 0<b_i<1\,,\quad|\lambda_i|\le q_0\,.
\end{equation}
This is a path of three edges whose port has field~$\lambda_3$. A constant~$F$ is a single vertex with field~$F$, and~$|F|\le q_0$. Real maps have real fields.
\end{lemma}

Write~$\phi=\phi_{1/2}$, and for~$\ell\in(\frac12,1)$ put~$c_0=\phi_{-1/2}(\ell)$ and~$b_0=\frac12\ell\phi(\ell)$. The \emph{head} is the formula
\begin{equation}\label{eq:head}
 \Psi(w)=\ell\,\phi_{b_0}\Bigl(-\ell\,\phi\bigl(\ell\phi(w)\bigr)\cdot\phi_\ell\bigl(-c_0\phi(0)\bigr)\Bigr)\,,
\end{equation}
that is, the tree in~\cref{fig:head}. It has depth three, and its port~$w$ has field one.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[treefig,x=1cm,y=1cm,font=\small]
  \node[dep,anchor=base] at (-3,.62) {depth};
  \foreach \d in {0,...,3}{\node[dep] at (-3,-1.35*\d) {$\d$};}
  \foreach \p/\s in {F/0,C/6.6}{
    \begin{scope}[xshift=\s cm]
      \node[vtx,label={[fld]left:$\ell$}] (\p0) at (0,0) {};
      \node[vtx,label={[fld]left:$-\ell$}] (\p1) at (0,-1.35) {};
      \node[vtx,label={[fld]left:$\ell$}] (\p2) at (-1.2,-2.7) {};
      \node[vtx,label={[fld]right:$-c_0$}] (\p3) at (1.2,-2.7) {};
      \draw[bond] (\p0) -- node[act,right] {$b_0$} (\p1);
      \draw[bond] (\p1) -- node[act,above left=-1pt] {$1/2$} (\p2);
      \draw[bond] (\p1) -- node[act,above right=-1pt] {$\ell$} (\p3);
    \end{scope}}
  \node[head] at (0,.62) {\textbf{Full head}};
  \node[port] (W) at (-1.2,-4.05) {};\node[inp] at (W.south) {$w$};
  \node[vtx,label={[fld]right:$0$}] (O) at (1.2,-4.05) {};
  \draw[bond] (F2) -- node[act,left] {$1/2$} (W);
  \draw[bond] (F3) -- node[act,right] {$1/2$} (O);
  \node[ratio,anchor=west] at (.25,0) {$\Psi(w)$};
  \begin{scope}[xshift=6.6cm]
  \node[head] at (0,.62) {\textbf{Free cut}};
  \draw[ghost] (C2) -- (-1.2,-4.05); \node[gport] at (-1.2,-4.05) {};
  \draw[ghost] (C3) -- (1.2,-4.05); \node[circle,fill=black!30,inner sep=0pt,minimum size=5pt] at (1.2,-4.05) {};
  \draw[cut,line width=1pt] (-2,-3.375) -- (2,-3.375);
  \node[ratio,anchor=west,font=\footnotesize] at (2.1,-3.375) {free cut};
  \node[ratio,anchor=west] at (.25,0) {$0=\ell\,\phi_{b_0}(-b_0)$};
  \node[ratio,anchor=west] at (.25,-1.35) {$-b_0=-\ell\,\phi(\ell)\,\phi_\ell(-c_0)$};
  \end{scope}
\end{tikzpicture}
\caption{The head~$\Psi(w)$ in~\eqref{eq:head}. Filled dots are vertices with their fields, edges are labeled by~$b=1/\beta$, and the open dot is the port, with field one, where the tree with root ratio~$w$ is attached. Values in red are ratios. Deleting all vertices below depth~$2$ keeps the four upper fields and forces the root ratio to~$0$.}\label{fig:head}
\end{figure}

\begin{lemma}[The head]\label{lem:head}
\begin{enumerate}[label=(\alph*)]
 \item If all vertices of depth three are deleted from the head, its root ratio is~$0$.
 \item Let~$\mathcal{F}$ be a compact family of fractional linear maps whose images of~$\overline{\D}$ lie in a common compact subset of~$\D$. If~$\ell$ is close enough to one, then the maps~$\Psi^{-1}\circ F$ with~$F\in\mathcal{F}$ satisfy the hypotheses of~\cref{lem:path}.
\end{enumerate}
\end{lemma}

\begin{lemma}[Addition by two products]\label{lem:add}
Let~$K\subset\HH$ be compact. There are~$s>0$, $b_*\in(0,1)$ and fractional linear~$f_1,f_2,g_1,g_2$ of modulus less than one on~$K$ such that
\begin{equation}\label{eq:add}
 h\bigl(s(U+V)\bigr)=\phi_{b_*}\bigl(f_1(U)g_1(V)\bigr)\,\phi_{b_*}\bigl(f_2(U)g_2(V)\bigr)\qquad(U,V\in K)\,.
\end{equation}
Consequently, for fractional linear maps~$f,g$ from~$\overline{\D}$ into~$K$, the map~$(X,X')\mapsto h(s(f(X)+g(X')))$ is a tree of depth four with two ports for each input. Its root has field one. If~$f$ and~$g$ range over compact families, all other fields have modulus at most some~$q_0<1$.
\end{lemma}

\Cref{fig:parts} shows the path~\eqref{eq:path} and the tree of~\cref{lem:add}. Each input has two ports, one below each of the two edges at the root.

\subsection{Assembling one call}\label{sec:tree-call}

Every part must work for every input in the closed disk, because the values after a cut are not exact. So a call returns~$X=R/\theta$ with~$\theta=\sqrt q$, and its inputs~$X_1,\dots,X_4$ range over~$\overline{\D}$. The room between~$|R|\le q$ and~$|R|\le\theta$ is used once, in the last step. Put~$a=h(\theta X_1)$, $b=h(\theta X_2)$, $c=h(\theta X_3)$, $d=h(\theta X_4)$ and~$m_\theta=h(\theta)$. The map~$h$ sends the disk~$|w|\le\theta$ onto the disk that meets the real axis in~$m_\theta$ and~$1/m_\theta$, and~$1/h(w)=h(-w)$. So~$a,b,c,d$ and their reciprocals all have real part at least~$m_\theta$ and modulus at most~$1/m_\theta$.

\paragraph{Without shifts.} The recursion~\eqref{eq:local} consists of three sums followed by one map:
\begin{gather*}
 Z_U=h\bigl(s(a^{-1}+prc)\bigr)\,,\qquad Z_V=h\bigl(s(b^{-1}+prd)\bigr)\,,\\
 Z=h\Bigl(s\Bigl(\frac{p}{h(Z_U)/s}+\frac{r}{h(Z_V)/s}\Bigr)\Bigr)\,,\qquad X=\frac{\omega}{\theta}\,h\Bigl(\frac{h(Z)}{s}\Bigr)\,.
\end{gather*}
\Cref{lem:add} needs only one thing: every summand keeps a fixed distance from the imaginary axis and stays bounded. This fails twice: $prc$ vanishes when~$pr=0$, and~$p/(h(Z_U)/s)$ is unbounded as~$Z_U\to1$, where~$h(Z_U)=0$.

\paragraph{With one shift.} Put~$\delta=m_\theta/3$. We take~$2\delta$ from~$a^{-1}$, which keeps real part at least~$m_\theta-2\delta=\delta$. One~$\delta$ goes to~$prc$. The other is returned in the next line, where it keeps~$\delta+h(Z_U)/s$ away from zero. The~$\delta$ added to each term of the third line is removed in the last line:
\begin{align}
 Z_U&=h\Bigl(s\Bigl[\bigl(a^{-1}-2\delta\bigr)+\bigl(prc+\delta\bigr)\Bigr]\Bigr)\,,\label{eq:ZU}\\
 Z_V&=h\Bigl(s\Bigl[\bigl(b^{-1}-2\delta\bigr)+\bigl(prd+\delta\bigr)\Bigr]\Bigr)\,,\label{eq:ZV}\\
 Z&=h\Bigl(s\Bigl[\Bigl(\delta+\frac{p}{\delta+h(Z_U)/s}\Bigr)+\Bigl(\delta+\frac{r}{\delta+h(Z_V)/s}\Bigr)\Bigr]\Bigr)\,,\label{eq:Z}\\
 X&=\Psi\bigl(J(Z)\bigr)\,,\qquad J=\Psi^{-1}\circ F\,,\qquad F(z)=\frac{\omega}{\theta}\,h\Bigl(\frac{h(z)}{s}-2\delta\Bigr)\,.\label{eq:X}
\end{align}
Now every summand in~\eqref{eq:ZU}--\eqref{eq:Z} lies in the compact set~$K=\{z:\Rea z\ge\delta,\ |z|\le2/\delta\}\subset\HH$. Take~$s$ from~\cref{lem:add} for this~$K$, and fix~$\ell$ by~\cref{lem:head}(b) for the maps~$F$ in~\eqref{eq:X}. All these choices depend only on~$q$.

Each line is one part. Lines~\eqref{eq:ZU} and~\eqref{eq:ZV} are additions as in~\cref{lem:add}, with~$X_1\mapsto h(-\theta X_1)-2\delta$ and~$X_3\mapsto pr\,h(\theta X_3)+\delta$, and likewise for~$X_2,X_4$. Line~\eqref{eq:Z} is an addition with inputs~$Z_U$ and~$Z_V$. Line~\eqref{eq:X} is a head whose port receives the path of~\cref{lem:path} for~$J$.

\begin{lemma}[One call]\label{lem:call}
The call is a tree with all its ports at depth~$3+3+4+4=14$, four for each~$X_i$. For all~$X_1,\dots,X_4\in\overline{\D}$ its root ratio is~$X=R/\theta$, with~$R$ given by~\eqref{eq:local}.
\end{lemma}

\paragraph{Assembling the tree.}
Replace every non-leaf call of the recursion by the tree of~\cref{lem:call}, and every leaf call with ratio~$R$ by a single vertex with field~$R/\theta$. Attach the trees of the child calls at the ports. Multiply the fields at the roots of the two root calls by~$\theta$, and join them by an edge~$g$ of activity~$\beta_e$. This is~$T$.

\subsection{Proofs}\label{sec:tree-proofs}

\begin{proof}[Proof of~\cref{lem:path}]
Choose~$\sigma<1$ close to one. By compactness there is~$r_0<1$ such that for all small~$\eps\ge0$ and all~$F\in\mathcal{F}$ the map
\begin{equation*}
 G(w)=\sigma^{-1}F\bigl(\sigma^{-1}\phi_{-\eps}(w/\sigma)\bigr)
\end{equation*}
has modulus at most~$r_0$ on~$\overline{\D}$. Since~$\phi_{-\eps}$ is the inverse of~$\phi_\eps$, we have~$F(X)=\sigma\,G(\sigma\,\phi_\eps(\sigma X))$.

\emph{Decomposing~$G$.} Let~$F$ be nonconstant and write~$G(w)=(Pw+Q)/(Sw+T)$. The image of~$\D$ under~$G$ is a disk with center~$u=(Q\overline{T}-P\overline{S})/D_0$ and radius~$\varrho=|PT-QS|/D_0$, where~$D_0=|T|^2-|S|^2>0$. Put~$\psi_\alpha(z)=(z+\alpha)/(1+\overline{\alpha}z)$ and
\begin{equation*}
 \alpha=\frac{2u}{B_0+\sqrt{B_0^2-4|u|^2}}\,,\qquad B_0=1+|u|^2-\varrho^2\,.
\end{equation*}
Since~$|u|+\varrho<1$, we have~$B_0>2|u|$, and~$\psi_{-\alpha}\circ G$ maps~$\D$ onto a disk centered at zero. Hence~$G=\psi_\alpha(\zeta\,\psi_\gamma)$ with~$\gamma\in\D$ and~$0<|\zeta|\le r_0$. Suppose~$\alpha,\gamma\ne0$ and put~$\hat\alpha=\alpha/|\alpha|$, $\hat\gamma=\gamma/|\gamma|$. Since~$\psi_\alpha(z)=\hat\alpha\,\phi_{|\alpha|}(z/\hat\alpha)$, we obtain
\begin{equation*}
 F(X)=\sigma\hat\alpha\;\phi_{|\alpha|}\left(\frac{\zeta\hat\gamma}{\hat\alpha}\;\phi_{|\gamma|}\left(\frac{\sigma}{\hat\gamma}\;\phi_\eps(\sigma X)\right)\right),
\end{equation*}
which is~\eqref{eq:path} with~$q_0=\max(\sigma,r_0)$. For real maps all quantities are real.

\emph{Choosing~$\eps$ so that~$\alpha,\gamma\ne0$.} Write~$\sigma^{-1}F(X/\sigma)=(AX+B)/(CX+D_1)$. Then
\begin{equation*}
 (P,Q,S,T)=\bigl((A-\eps B)/\sigma\,,\ B-\eps A\,,\ (C-\eps D_1)/\sigma\,,\ D_1-\eps C\bigr)\,.
\end{equation*}
If~$\alpha=0$ then~$Q\overline{T}-P\overline{S}=0$, and if~$\gamma=0$ then~$S\overline{T}-P\overline{Q}=0$. Both are polynomial equations of degree at most two in the real variable~$\eps$. At~$\eps=\pm1$ their left sides equal~$(1-\sigma^{-2})Q\overline{T}$ and~$-\eps(|T|^2-|Q|^2)/\sigma$. For both signs~$|Q|<|T|$, because~$Q/T$ is the value at~$-\eps\sigma$ of the map~$G$ with~$\eps=0$, and for at least one sign~$Q\ne0$, because~$F$ is not constant. So neither polynomial vanishes identically, and among any five small positive values of~$\eps$ at least one is allowed.
\end{proof}

\begin{proof}[Proof of~\cref{lem:head}]
\emph{Part~(a).} The vertices of depth three contribute the factors~$\phi(w)$ and~$\phi(0)$ in~\eqref{eq:head}, and the deletion removes them. Since~$\phi_{1/2}(c_0)=\ell$, we have~$\phi_\ell(-c_0)=\frac12$. The child of the root therefore has ratio~$-\frac12\ell\phi(\ell)=-b_0$, and the root has ratio~$\ell\,\phi_{b_0}(-b_0)=0$.

\emph{Part~(b).} As~$\ell\uparrow1$ we have~$c_0\to1$, $b_0\to\frac12$ and~$\phi_\ell(-c_0/2)\to1$. So~$\Psi$ tends to~$\phi(-\phi(\phi(w)))=-\phi(w)$, a disk automorphism, uniformly near~$\overline{\D}$. Its inverse maps the given compact subset of~$\D$ into a compact subset of~$\D$, and by uniform convergence so does~$\Psi^{-1}$ for~$\ell$ close to one.
\end{proof}

\begin{proof}[Proof of~\cref{lem:add}]
Put~$x=sU$ and~$y=sV$. We want~$h(x+y)=N_-/N_+$ with~$N_\pm=1\pm(x+y)$, written as~$(N_-/Q)(Q/N_+)$. Each factor should be the contribution~$\phi_{b_*}(W_i)$ of one edge, so
\begin{equation*}
 W_1=\phi_{-b_*}\Bigl(\frac{N_-}{Q}\Bigr)=\frac{N_--b_*Q}{Q-b_*N_-}\,,\qquad W_2=\phi_{-b_*}\Bigl(\frac{Q}{N_+}\Bigr)=\frac{Q-b_*N_+}{N_+-b_*Q}\,,
\end{equation*}
and each~$W_i$ should be a function of~$x$ times a function of~$y$. A polynomial~$a_0+a_1x+a_2y+a_3xy$ with~$a_0\ne0$ equals~$(a_0+a_1x)(a_0+a_2y)/a_0$ exactly when~$a_0a_3=a_1a_2$. For~$\zeta>1$ take
\begin{equation*}
 Q=1+\zeta(x-y)-(1+\zeta^2)xy\,,\qquad b_*+b_*^{-1}=1+\zeta^2\,,\quad 0<b_*<1\,.
\end{equation*}
In each of~$N_--b_*Q$, $Q-b_*N_-$, $Q-b_*N_+$ and~$N_+-b_*Q$ we have~$a_0=1-b_*$ and~$a_0a_3-a_1a_2=-1+(1+\zeta^2)b_*-b_*^2=0$. So all four split, and~$W_i(x,y)=W_i(x,0)\,W_i(0,y)$.

It remains to keep the factors inside the disk. As~$s\downarrow0$, uniformly on~$K^2$,
\begin{equation*}
 W_1=1-s\,\frac{1+b_*}{1-b_*}\bigl((\zeta+1)U-(\zeta-1)V\bigr)+O(s^2)\,,
\end{equation*}
and~$W_2$ is the same with~$U$ and~$V$ exchanged. Choose~$\zeta$ so close to one that~$(\zeta+1)\min_K\Rea z>(\zeta-1)\max_K\Rea z$, and then~$s$ so small that all denominators are nonzero and~$|W_1|,|W_2|<1$ on~$K^2$. Multiplying the two factors of~$W_i$ by reciprocal positive constants, we can make their maxima on~$K$ equal. This gives~$W_i=f_i(U)g_i(V)$ and~\eqref{eq:add}.

For the tree, read the right side of~\eqref{eq:add} as a formula: a root with field one and two edges with~$b=b_*$, and below the~$i$-th edge a vertex at which a path for~$f_i\circ f$ and a path for~$g_i\circ g$ meet. These maps form compact families satisfying the hypotheses of~\cref{lem:path}, which gives depth~$1+3$ and the bound on the fields.
\end{proof}

\begin{proof}[Proof of~\cref{lem:call}]
First we check the hypotheses of the parts. In lines~\eqref{eq:ZU} and~\eqref{eq:ZV}, $a^{-1}-2\delta$ has real part at least~$m_\theta-2\delta=\delta$ and modulus at most~$1/m_\theta+2\delta$, and~$prc+\delta$ has real part at least~$\delta$ and modulus at most~$1/m_\theta+\delta$. Both moduli are at most~$2/\delta$ because~$1/m_\theta=1/(3\delta)$ and~$\delta<1$. In line~\eqref{eq:Z}, for~$Z_U\in\overline{\D}$ the number~$w=\delta+h(Z_U)/s$ is infinite or has real part at least~$\delta$, so~$p/w$ has modulus at most~$1/\delta$ and nonnegative real part, and~$\delta+p/w$ lies in~$K$. In line~\eqref{eq:X}, for~$z\in\overline{\D}$ the number~$h(z)/s-2\delta$ is infinite or has real part at least~$-2\delta$. Since~$q/\theta=\theta$ and~$2\delta<m_\theta$, this gives
\begin{equation*}
 |F(z)|\le\theta\,\frac{1+2\delta}{1-2\delta}<\theta\,\frac{1+m_\theta}{1-m_\theta}=1\,,
\end{equation*}
and by the choice of~$\ell$, \cref{lem:path} applies to~$J$.

The parameters~$(p,r,\omega)$ range over a compact set, so all these maps form compact families. The depths add up to~$14$, and each~$X_i$ has two ports in each of the two additions above it. For the value, read the lines from the bottom up: \eqref{eq:ZU} and~\eqref{eq:ZV} give~$\delta+h(Z_U)/s=a^{-1}+prc$ and~$\delta+h(Z_V)/s=b^{-1}+prd$, then~\eqref{eq:Z} gives~$h(Z)/s=Y+2\delta$, and~\eqref{eq:X} gives~$X=F(Z)=\omega h(Y)/\theta=R/\theta$.
\end{proof}

\begin{proof}[Proof of~\cref{thm:tree}]
\emph{Value.} The recursion terminates, so~$T$ is finite. By~\cref{lem:call} and induction on the recursion, the tree of a call has root ratio~$R/\theta$. After the factor~$\theta$ the two roots have the ratios of the two root calls, and~$P_{T,g}=P_{G,e}$ by the paragraph on joining the two halves.

\emph{Cuts.} We claim that the tree of a call, cut at distance~$14k+2$ from its root, has root ratio~$1/\theta$ times the value of the call cut at depth~$k$. A leaf call is a single vertex, so nothing is cut. For a non-leaf call and~$k=0$, only the head up to depth two remains, and its root ratio is~$0$ by~\cref{lem:head}(a). For~$k\ge1$ the whole call remains. Each port at depth~$14$ carries a child call cut at distance~$14(k-1)+2$, which by induction supplies the value of the child call cut at depth~$k-1$. \Cref{lem:call} holds for all inputs in~$\overline{\D}$, so it applies to these values. The vertices of each half of~$T$ are nearer to the end of~$g$ in that half, so~$T_{\le14k+2}$ cuts both root calls at radius~$14k+2$, and~$P_{T_{\le14k+2},g}=\widehat{P}_{G,e}(k)$.

\emph{Degrees and activities.} In every formula above each vertex has at most two branches, and attaching trees at ports does not change this. Counting~$g$ at the two roots, all degrees are at most three. All edges have~$b\in(0,1)$, so their activities~$1/b$ are finite and greater than one, and~$\beta_e\ge1$.

\emph{Fields.} A field of modulus one occurs only at the port of a head and at the root of an addition. Each is multiplied by an end field of a path, namely the path for~$J$ or a path inside the outer addition, or by the single vertex of~$J$ if~$J$ is constant. By~\cref{lem:path,lem:add} these have modulus at most some~$q_0<1$. All other fields have modulus at most~$\max(\ell,c_0,\theta,q_0)$, and multiplying fields at a port only decreases the modulus. This gives~$q_*<1$, which depends only on~$q$, hence only on~$\Delta$ and~$\lambda_{\max}$. Real input gives real fields.

\emph{Generation.} The constants~$\theta$, $\delta$, $s$, $b_*$, $\ell$ are fixed once from~$q$. Each path is computed from~$(p,r,\omega)$ by a bounded number of arithmetic operations and square roots, testing five fixed small values of~$\eps$ in the proof of~\cref{lem:path}. A depth-first traversal of the recursion therefore generates~$T_{\le j}$ in~$O_{\Delta,\lambda_{\max}}(2^j)$ operations after linear preprocessing.
\end{proof}

\begingroup
\small
\renewcommand{\refname}{\large References}
\let\originalbibliography\thebibliography
\renewcommand{\thebibliography}[1]{\originalbibliography{#1}\setlength{\itemsep}{1.5pt}}
\bibliographystyle{alpha}
\bibliography{stability-ising}
\endgroup

\end{document}